\documentclass[12pt,letterpaper]{article}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{enumitem}
\usepackage[bottom]{footmisc}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\1}{\mathbf 1}
\newcommand{\F}{\mathcal F}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\st}{\mathrm{st}}
\newcommand{\fdd}{\mathrm{fdd}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\dimH}{\dim_{\mathrm H}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\title{Critical tangents and local multifractal spectra of tempered multifractional multistable motion}
\author{Zhenyu Sun}
\date{November 27, 2026}
\hypersetup{pdftitle={Critical tangents and local multifractal spectra of tempered multifractional multistable motion},pdfauthor={Zhenyu Sun}}

\begin{document}
\maketitle
\begin{abstract}
We study a tempered moving average with Hurst parameter $H(t)$ at the
observation time and stability index $\alpha(x)$ at the noise location.
Suppose $\alpha$ is continuous at $u$ and the increments of $H$ have
a profile at scale $r^{H(u)}$. The tangent is the sum of a linear
fractional stable motion independent of the original noise and the
profile multiplied by the Hurst derivative of the original field.
Convergence holds stably in finite-dimensional distributions and in
$L^p(K)$ on each compact interval $K$ for $0<p<\alpha(u)$. At
$H(u)\alpha(u)=1$ we give conditions for convergence in the Skorokhod
$M_1$ topology. For the spectrum, assume $H$ is continuous and locally
Lipschitz off $u$, with $q=H-1/\alpha$ positive off $u$ and
$q(u)\ge0$. If $1/\alpha$ is $\gamma$-H\"older for $\gamma\ge1/2$,
a comparison with a fractional integral gives the exact local spectrum
$\alpha(u)(s-q(u))$ for $q(u)<s<H(u)$. If $3\gamma>1+1/\alpha(u)$
and the pointwise exponent at $u$ equals $H(u)$ almost surely, the local
behavior of $H$ determines the upper endpoint. We exhibit critical
contacts with pointwise exponent $H(u)$ and local uniform exponent zero,
although all nearby pointwise exponents are positive.
\end{abstract}

\noindent\textit{Keywords.} Multistable random measure, multifractional motion,
stable convergence, Young integral, Skorokhod topology, multifractal spectrum.

\medskip
\noindent\textit{2020 Mathematics Subject Classification.}
60G17, 60G18, 60G52, 60F17, 28A80.

\tableofcontents

\section{Introduction}

Consider a moving average $Y(t,h)$ driven by an independently scattered
multistable random measure, and let $X(t)=Y(t,H(t))$. Two terms contribute
to the increment of $X$ near $u$. Translating the kernel samples fresh
noise near $u$, while changing its order evaluates the same random field
at a new parameter. When the change in $H$ is of order $r^{H(u)}$ at
distance $r$, both terms can appear in the tangent process. They have
different limits even though the same noise drives them at every scale.

\subsection{The tangent process}

We use the multistable random measure of Falconer and Liu \cite{FL12}.
Its stability index $\alpha(x)$ enters both the characteristic functional
and the kernel at the source location $x$. Fan and L\'evy V\'ehel
studied the tempered fractional multistable and tempered multifractional
stable models separately and proposed combining them \cite{FLV19}.
For constant Hurst order, their proof of localisability already exhibits
the cancellation between the rescaled kernel and the control measure
\cite[Propositions~8.1--8.2]{FLV19}. Ayache and Hamonier \cite{AH}
combined a spatial index with a variable order in a Riemann--Liouville
model and obtained a wavelet representation for $C^{1+\rho}$ indices.
Bierm\'e and Lacaux \cite{BL13} studied a different coupling through a
parameter-indexed LePage series. Mies and Sikkens
\cite[Proposition~3.4]{MS26} place a random Hurst exponent at the source
and keep the stability index constant. Their tangent is a fractional
stable integral with the Hurst exponent frozen at the base point.

Write $h=H(u)$ and $A=\alpha(u)$. If $r^{-h}(H(u+rv)-h)\to g(v)$,
we prove that
\[
 r^{-h}\{X(u+rv)-X(u)\}
 \xrightarrow[\fdd]{\st}L_{h,A}(v)+g(v)D_u,
 \qquad D_u=\partial_hY(u,h).
\]
The convergence is stable relative to the original noise.
The linear fractional stable motion $L_{h,A}$ is independent of that
noise, whereas $D_u$ is a functional of it. In the constant-index theory,
Stoev and Taqqu developed the parameter expansion \cite{ST04}
and studied the regimes in which either the frozen-order increment or
the parameter derivative dominates
\cite[Theorems~1 and~2]{ST05}. Here continuity of $\alpha$ at $u$
suffices for the balanced finite-dimensional limit at every $0<h<1$.
On compact time intervals the limit holds in $L^p$ for $0<p<A$ and,
when $hA>1$ and $H$ is continuous near $u$, in the uniform topology.

At $hA=1$, $L_{h,A}$ is a L\'evy motion. Under the hypotheses of
Theorem~\ref{thm:M1}, each large noise atom produces a short transition
that converges to a jump in the scalar Skorokhod $M_1$ topology.
The theorem allows either a positive contact
$H(u+s)-1/\alpha(u+s)\ge c|s|^h$ or a nonnegative difference together
with the modulus condition $\omega_H(s)|\log s|\to0$.
A continuous Hurst function can violate $M_1$ tightness even when the
finite-dimensional tangent and the pointwise exponent persist.
Related $M_1$ limits for L\'evy-driven convolution integrals appear
in \cite{PR15}.

\subsection{Path regularity and local spectra}

Put $\beta=1/\alpha$ and $q=H-\beta$. Let $B$ denote the additive noise
on a compact source interval $J$ and write $b_J=\sup_J\alpha$.
For $\beta\in C^\gamma(J)$ with $\gamma>1-1/b_J$, the kernel is Young
integrable against $B$ wherever $q>0$. The small jumps of $B$ satisfy
\[
 \E V_p(B^{\le\varepsilon};J)^p
 \le C|J|\varepsilon^{p-b_J},\qquad \max(1,b_J)<p<2 .
\]
This estimate controls the error from removing small marks in the
critical $M_1$ limit. It also gives the finite $p$-variation needed for
the path representation. For general variation criteria for Markov
processes, see \cite{Man04}. At the critical boundary we also allow
continuous indices of bounded variation under a Dini condition on their
variation measures.

On a rectangle with $h'>\beta(t)$, the leading term of $Y(t,h')$ is
$\Gamma(h'-\beta(t)+1)I_{\ell+}^{h'-\beta(t)}B(t)$.
The remainder and its derivatives in $h'$ are uniformly
$\gamma$-H\"older in $t$. To compare pointwise exponents we freeze the
order at the observation point before estimating the difference of the
two kernels. The oscillation of $B$ then gives a sharper error bound
than the uniform H\"older estimate alone.

Set $q_0=h-1/A$. Suppose that $H$ is continuous, locally Lipschitz
away from $u$, and that $q>0$ on a punctured neighborhood of $u$ with
$q_0\ge0$. Under the local Young condition, the exact local spectrum is
\[
 d_X(s,u)=A(s-q_0),\qquad
 q_0<s<\min\left\{h,q_0+\frac{\gamma}{A(1-\gamma)}\right\}.
\]
We read the quotient as infinity for $\gamma=1$. Thus $\gamma\ge1/2$
gives the entire open interval $(q_0,h)$. If $3\gamma>1+\beta(u)$,
the pointwise exponents on the punctured neighborhood agree with those
of the corresponding fixed-order fractional integrals. If also
$h_X(u)=h$, the exact upper endpoint has dimension one whenever $H$
exceeds $h$ arbitrarily close to $u$. At a local maximum it has the
local Hausdorff dimension of $\{H=h\}$, which can take any value in
$[0,1]$. The proof uses the localized approximation theorem of Barral
and Seuret \cite{BS11} and an isolated-jump argument for the primitive
of $B$, related to the jump estimates of Balan\c ca \cite{Bal14}.

Section~\ref{sec:tangent} proves the tangent limits and
Section~\ref{sec:rough} develops the Young representation and the
fixed-order comparison. Section~\ref{sec:M1} treats the critical
path limit. Sections~\ref{sec:spectrum} and~\ref{sec:contact} give
the spectra and the critical-contact examples. The Poisson estimates
for continuous $\alpha$ are proved in Appendix~\ref{app:Poisson}.

We use $C^\gamma$, $0<\gamma<1$, for the ordinary uniform H\"older
class.  Whenever the endpoint $\gamma=1$ is included in a H\"older
condition, it denotes the Lipschitz class.  Explicit assumptions
$H\in C^1$ retain their usual meaning of continuous differentiability.
All pathwise assertions are made on the common events specified in the
proofs.  Exponent and dimension statements at a fixed deterministic base
point are almost-sure statements for that point, unless simultaneity is
stated.

\section{The common-noise field and its critical tangent}\label{sec:tangent}

\subsection{Stochastic integration and parameter differentiation}

Let $\alpha:\R\to[a,b]$ be measurable, where $0<a\le b<2$, and let
$M_\alpha$ be a symmetric independently scattered random measure satisfying
\begin{equation}\label{eq:char}
 \E\exp\left(i\int f(x)M_\alpha(\dd x)\right)
 =\exp\left(-\int_\R |f(x)|^{\alpha(x)}\dd x\right).
\end{equation}
The admissible integrands are the measurable functions $f$ with finite
modular $\rho_\alpha(f)=\int_\R |f(x)|^{\alpha(x)}\dd x$.
Put $\beta=1/\alpha$ and fix $\lambda>0$. For $h\in(0,1)$ set
\begin{align}
 \phi_{h,x}(y)&=e^{-\lambda y_+}y_+^{h-\beta(x)},\notag\\
 K(t,h;x)&=\phi_{h,x}(t-x)-\phi_{h,x}(-x),\label{eq:kernel}\\
 Y(t,h)&=\int_\R K(t,h;x)M_\alpha(\dd x),
 \qquad X(t)=Y(t,H(t)).\label{eq:model}
\end{align}
Here $H:\R\to(0,1)$ is deterministic and measurable. For every real
$\zeta$, we define $y_+^\zeta=y^\zeta$ for $y>0$ and zero for $y\le0$.
In particular $y_+^0=\1_{\{y>0\}}$. Values of a deterministic kernel at its diagonal do
not change its stochastic integral. Later, a right-continuous version fixes
the values at random jump times.

Write $\F_M=\sigma(M_\alpha)$, completed in the usual way. Stable convergence
relative to $\F_M$ means joint convergence with every bounded
$\F_M$-measurable random variable, on an extension that carries the limiting
independent noise.

\begin{lemma}[Poisson realization and a local moment bound]\label{lem:Poissonmoment}
There is a common Poisson realization of the random measure in
\eqref{eq:char} with intensity
\begin{equation}\label{eq:Levy}
 \nu(\dd x,\dd j)=c(\alpha(x))|j|^{-1-\alpha(x)}\dd x\dd j,
 \qquad
 c(A)\int_{\mathbb R}(1-\cos j)|j|^{-1-A}\dd j=1.
\end{equation}
For every admissible deterministic $f$ and $z>0$,
\begin{equation}\label{eq:tail}
 \PP\left(\left|\int f\dd M_\alpha\right|>z\right)
 \le C\rho_\alpha(f/z).
\end{equation}
If $f$ is supported on a set $U$ on which $\alpha\ge a_U>p>0$, and
$\rho_\alpha(f/\sigma)\le1$, then
\begin{equation}\label{eq:localmoment}
 \E\left|\int f\dd M_\alpha\right|^p
 \le \left(1+\frac{Cp}{a_U-p}\right)\sigma^p.
\end{equation}
In particular, modular convergence to zero of such kernels implies
convergence to zero in $L^p$.
\end{lemma}

\begin{proof}
The normalization $c$ is positive and continuous on every compact subset
of $(0,2)$.  For an admissible $f$, use the finite Poisson sum over
$|f(x)j|>1$ and the compensated integral over $|f(x)j|\le1$.
The former region has finite intensity, and the latter integral has
finite second moment, both bounded by constants times
$\rho_\alpha(f)$.  Symmetry removes the imaginary compensator terms. The change of variable $j\mapsto f(x)j$ in the characteristic exponent
gives \eqref{eq:char}.  The same construction for finitely many kernels
gives their joint law and independent scattering on disjoint source sets.

For the tail estimate, split at $|f(x)j|=z/2$.  The probability of a
large jump is at most $C\rho_\alpha(f/z)$.  The variance of the
remaining compensated sum is at most $Cz^2\rho_\alpha(f/z)$, so
Chebyshev's inequality proves \eqref{eq:tail}.
For $s\ge1$, the assumptions of the moment assertion imply
\[
 \PP\left(\left|\int f\dd M_\alpha\right|>s\sigma\right)
 \le Cs^{-a_U}.
\]
Integration of this bound proves \eqref{eq:localmoment}.
If $0<\rho_\alpha(f_n)\le1$, then $\sigma_n=\rho_\alpha(f_n)^{1/b}$ satisfies
$\rho_\alpha(f_n/\sigma_n)\le1$, and $\sigma_n\to0$ when the
modular tends to zero.
\end{proof}

\begin{lemma}[Existence and parameter derivatives]\label{lem:derivative}
The integrals in \eqref{eq:model} exist for every $(t,h)\in\R\times(0,1)$.
For every integer $m\ge0$, differentiation $m$ times with respect to $h$
is valid in probability and gives the stochastic integral of
$\partial_h^m K$. These derivatives are continuous in probability in
$(t,h)$. In particular, for $h=H(u)$,
\begin{equation}\label{eq:D}
 D_u=\partial_hY(u,h)=\int_\R Q_u(x)M_\alpha(\dd x),
\end{equation}
where
\begin{align*}
 Q_u(x)={}&\1_{\{x<u\}}e^{-\lambda(u-x)}(u-x)^{h-\beta(x)}\log(u-x)\\
 &-\1_{\{x<0\}}e^{\lambda x}(-x)^{h-\beta(x)}\log(-x).
\end{align*}
One has $D_0=0$. If $u\ne0$, $D_u$ is nondegenerate and has a smooth density.
\end{lemma}

\begin{proof}
On a compact order interval with lower endpoint $h_*>0$, the modular of a logarithmic
derivative near a moving singularity is bounded by a constant times
\[
 \int_0^1 y^{a h_*-1}(1+|\log y|^{mb})\dd y<\infty.
\]
Exponential tempering controls the left tail, with all polynomial and
logarithmic factors. Splitting off small neighborhoods of $t$ and $0$,
followed by dominated convergence on their complement, proves modular
continuity. For divided differences in $h$, the ordinary mean-value theorem
applied to the deterministic kernel gives the same envelope. Modular
convergence implies convergence in probability by \eqref{eq:char}. This
argument uses pointwise bounds on deterministic kernels and thus also applies when $a<1$.

If $u\ne0$, $Q_u$ is bounded away from zero on a positive-measure subset of
the interval between $0$ and $u$. Its characteristic function is consequently
bounded by $\exp(-c|\theta|^a)$ for large $|\theta|$. Fourier inversion,
with arbitrary polynomial weights, proves the last assertion.
\end{proof}

\begin{remark}[Measurable versions]\label{rem:measurable}
We use a jointly measurable version of $Y$ and its parameter derivatives.
On each compact parameter rectangle, the fields are uniformly continuous in probability.  Choose deterministic finite grids with mesh
tending to zero so rapidly that the probability of an approximation error
larger than $2^{-n}$ is at most $2^{-n}$, uniformly over parameters.
The grid fields are jointly measurable.  For each fixed parameter,
Borel--Cantelli identifies their measurable pointwise limit with the
given stochastic integral.  A countable exhaustion supplies the version
on the whole parameter domain.  The pathwise versions constructed below
agree with it almost surely at each fixed parameter. Continuous local versions
coincide on overlaps by continuity from a countable dense set.
\end{remark}

\subsection{The critical stable tangent}

For $A\in(0,2)$ and $h\in(0,1)$, let
\begin{equation}\label{eq:LFSM}
 L_{h,A}(v)=\int_\R F_{h,A}(v,z)\widetilde M_A(\dd z),\qquad
 F_{h,A}(v,z)=(v-z)_+^{h-1/A}-(-z)_+^{h-1/A},
\end{equation}
where $\widetilde M_A$ is a symmetric $A$-stable random measure with
Lebesgue control measure, independent of $\F_M$.

\begin{theorem}[Critical stable tangent]\label{thm:tangent}
Fix $u\in\R$, put $h=H(u)$ and $A=\alpha(u)$, and assume that
$\alpha$ is continuous at $u$. Suppose that, for every $v\in\R$,
\begin{equation}\label{eq:profile}
 g_r(v):=\frac{H(u+rv)-h}{r^h}\longrightarrow g(v),\qquad r\downarrow0.
\end{equation}
Then, relative to $\F_M$,
\begin{equation}\label{eq:critical}
 \left\{\frac{X(u+rv)-X(u)}{r^h}\right\}_v
 \xrightarrow[\fdd]{\st}
 \{L_{h,A}(v)+g(v)D_u\}_v.
\end{equation}
In particular, the stable motion in the limit is independent of $D_u$.
For $v_1,\ldots,v_m$ and $\theta_1,\ldots,\theta_m$, the limiting
characteristic function is
\begin{equation}\label{eq:jointchar}
 \exp\left\{-\int_\R\left|\sum_j\theta_jF_{h,A}(v_j,z)\right|^A\dd z
 -\int_\R\left|\Big(\sum_j\theta_jg(v_j)\Big)Q_u(x)\right|^{\alpha(x)}\dd x
 \right\}.
\end{equation}
\end{theorem}

\begin{proof}
Decompose the increment as $A_r(v)+C_r(v)$, where
\begin{align*}
 A_r(v)&=r^{-h}\{Y(u+rv,h)-Y(u,h)\},\\
 C_r(v)&=r^{-h}\{Y(u+rv,H(u+rv))-Y(u+rv,h)\}.
\end{align*}
With $x=u+rz$ and $\alpha_r(z)=\alpha(u+rz)$, the kernel of $A_r(v)$ is
$r^{-1/\alpha_r(z)}F_{r,v}(z)$, where
\[
 F_{r,v}(z)=e^{-\lambda r(v-z)_+}(v-z)_+^{h-1/\alpha_r(z)}
            -e^{-\lambda r(-z)_+}(-z)_+^{h-1/\alpha_r(z)}.
\]
The positive-support convention is retained for every real power.
Consequently its joint characteristic exponent is exactly
\begin{equation}\label{eq:cancellation}
 \int_\R\left|\sum_j\theta_jF_{r,v_j}(z)\right|^{\alpha_r(z)}\dd z.
\end{equation}
The factor $r$ from the control measure cancels
$|r^{-1/\alpha_r(z)}|^{\alpha_r(z)}$. Near each kernel singularity, an
integrable envelope is a constant times
$1+|z-v_j|^{a h-1}+|z|^{a h-1}$, interpreted only on unit neighborhoods.
On the left tail, the mean-value theorem gives the envelope
$C|z|^{-1-a(1-h)}$. The term produced by tempering satisfies the same
bound because $(r|z|)e^{-c r|z|}$ is bounded. Thus dominated convergence
in \eqref{eq:cancellation} gives the frozen stable limit for all $0<h<1$.

For stable convergence, first fix $\delta>0$. The part of $A_r$ outside
$(u-\delta,u+\delta)$ tends to zero in probability because the time derivative of the moving kernel has a common envelope with finite
multistable modular there, and the normalization leaves a factor $r^{1-h}$.
The remaining part is independent of the noise outside this interval.
As $\delta\downarrow0$, these outside-noise sigma fields generate
$\F_M$. Indeed, truncating any admissible kernel to $|x-u|\ge\delta$
recovers the full kernel in the modular as $\delta\downarrow0$, hence
its integral in probability. Conditional-expectation approximation for a bounded
$\F_M$-measurable variable proves the asserted mixing, hence stable,
convergence of $A_r$.

Lemma~\ref{lem:derivative}, applied to divided differences, gives
\[
 C_r(v)=g_r(v)\left[D_u+o_{\PP}(1)\right].
\]
This holds jointly for any finite set of $v$'s. Stable Slutsky convergence
proves \eqref{eq:critical}, and independence gives \eqref{eq:jointchar}.
\end{proof}

\begin{remark}\label{rem:profile}
If \eqref{eq:profile} holds along all $r\downarrow0$, then
$g(cv)=c^h g(v)$ for every $c>0$. Thus
$g(v)=c_+v_+^h+c_-(-v)_+^h$, where $c_\pm=g(\pm1)$.
Local uniform convergence follows since for $0<|v|\le T$ the error is
$|v|^h|g_{r|v|}(\operatorname{sgn}v)-g(\operatorname{sgn}v)|$.
Subsequential limits may have other profiles. The law of $D_u$ is
determined by the spatial index on the support of $Q_u$. The tempering parameter disappears from $L_{h,A}$ but
remains in $D_u$. At the anchored point $u=0$, this derivative term vanishes.
\end{remark}

\begin{corollary}[Competing powers]\label{cor:competing}
Suppose $u\ne0$ and replace \eqref{eq:profile} by
$H(u+rv)-h=r^\eta g(v)+o(r^\eta)$, where $\eta>0$.
For $\eta>h$, normalization by $r^h$ gives $L_{h,A}$. At $\eta=h$ the limit is given by \eqref{eq:critical}.
For $\eta<h$, normalization by $r^\eta$ gives $gD_u$. These assertions concern finite-dimensional distributions
and have the same stable interpretation.
\end{corollary}

\subsection{Functional convergence away from the path boundary}

We record the localization fact used to retain the local moment range even
when $\alpha$ is smaller far from $u$.

\begin{lemma}[Smooth remote fields]\label{lem:remote}
Restrict the moving part of the kernel to sources at positive distance from
a compact interval of observation times. The resulting field, together with
the anchored term, has a modification smooth in $(t,h)$ on compact order
intervals in $(0,1)$. No continuity of $\alpha$ on the remote set is needed.
\end{lemma}

\begin{proof}
Every derivative of a prescribed finite order is bounded by a deterministic
envelope $w(x)$ with $\int w(x)^{\alpha(x)}\dd x<\infty$.
Use the Poisson realization of Lemma~\ref{lem:Poissonmoment}.
The atoms with $|j|w(x)>1$ are finite in number. The compensated remaining
sum has finite second moment in every prescribed finite-order Sobolev space,
since its Hilbert-valued variance is bounded by
$C\int w(x)^{\alpha(x)}\dd x$. Sobolev embedding, with the order chosen
arbitrarily large, gives the assertion on a countable exhaustion. The anchor
depends only on $h$ and is treated by the same logarithmic envelopes.
\end{proof}

\begin{theorem}[Functional critical limits]\label{thm:functional}
Under the hypotheses of Theorem~\ref{thm:tangent}, on every compact interval $K$,
\eqref{eq:critical} holds stably in $L^p(K)$ for every $0<p<A$.
For $p<1$, this space is equipped with the metric
$\int_K|f-g|^p$. If $hA>1$ and $H$ is continuous in a neighborhood of $u$,
the convergence also holds stably in $C(K)$ with its uniform norm.
\end{theorem}

\begin{proof}
Choose a fixed neighborhood $U$ of $u$ with $a_U=\inf_U\alpha>p$,
and split
\[
 Y^N(t,h')=\int_U\phi_{h',x}(t-x)M_\alpha(\dd x),\qquad S=Y-Y^N.
\]
The anchor belongs entirely to $S$, which is smooth near $(u,h)$ by
Lemma~\ref{lem:remote}. Put
$A_r^N(v)=r^{-h}(Y^N(u+rv,h)-Y^N(u,h))$.
Lemma~\ref{lem:Poissonmoment} bounds every near-field $p$th moment
by a constant times the $p$th power of its modular scale.  For $v\ne w$, substitute $x=u+rw+r|v-w|z$ in the modular of the
increment divided by $|v-w|^h$. The Jacobian cancels the variable
power of $r|v-w|$ as in \eqref{eq:cancellation}. The two kernels now
have singularities at $0$ and $\operatorname{sgn}(v-w)$, so the
same envelopes give a bound uniform in $v,w$ and small $r$. The
moment estimate yields
\begin{equation}\label{eq:incrementmoment}
 \E|A_r^N(v)-A_r^N(w)|^p\le C|v-w|^{ph},\qquad v,w\in K.
\end{equation}
Let $\pi_\delta v$ denote the left endpoint of the mesh cell containing
$v$, for a mesh of width at most $\delta$ in $K$. Integrating
\eqref{eq:incrementmoment} gives
\[
 \E\int_K |A_r^N(v)-A_r^N(\pi_\delta v)|^p\dd v
 \le C_K\delta^{ph}.
\] The same bound holds for $L_{h,A}$. Finite-dimensional
stable convergence and the converging-together argument therefore give
the $L^p$ assertion for the frozen part. Modular continuity of the divided
differences in Lemma~\ref{lem:derivative}, restricted to $U$, gives
$\sup_{v\in K}\E|Q_r^N(v)-\partial_hY^N(u,h)|^p\to0$, where $Q_r^N$
is the near-field parameter divided difference (the derivative when the
denominator vanishes). This proves the near parameter assertion.
The jointly measurable versions from Remark~\ref{rem:measurable}
and Fubini's theorem give measurable $L^p(K)$-valued variables.
The deterministic mesh approximations converge in the $L^p$ metric
in probability, which also identifies these versions with the variables
used in the finite-dimensional approximation argument.
Smoothness of $S$ gives $r^{-h}\Delta_tS\to0$ uniformly almost surely
and its normalized parameter correction converges uniformly to
$g\partial_hS(u,h)$. No remote $p$th moment is required.

When $hA>1$, choose $p$ with $1/h<p<\inf\alpha$ locally. Estimate
\eqref{eq:incrementmoment} gives tightness of the frozen part in $C(K)$.
To control the parameter increment, take a compact order interval $Q$
about $h$ with $h_*=\inf Q>1/p$, and fix $1/p<\xi<h_*$. On $U$, the
moment estimate makes stochastic integration a bounded linear map from
the variable-exponent space with its Luxemburg norm into $L^p(\Omega)$.
The kernel is differentiable in that norm at every order by the bounds
in Lemma~\ref{lem:derivative}. Its stochastic derivatives therefore
satisfy the fundamental theorem of calculus in $L^p(\Omega)$.

For $m=0,1$ the increment estimate for the logarithmic kernels of
orders $m$ and $m+1$, integrated over $Q$, yields
\[
 \E\big\|\partial_h^mY^N(t,\cdot)-\partial_h^mY^N(s,\cdot)
        \big\|_{W^{1,p}(Q)}^p\le C|t-s|^{p\xi}.
\]
Indeed, rescaling the time increment produces powers of
$1+|\log|t-s||$, which are absorbed by the strict inequality $\xi<h_*$.
The one-dimensional Sobolev embedding and Kolmogorov's criterion give
jointly continuous versions of $Y^N$ and its first derivative.
The integral identity in the order variable holds simultaneously by
continuity from rational triples. The parameter increment thus converges
uniformly in probability to $gD_u$ after the remote term is restored.
Joint tightness with each bounded $\F_M$-measurable variable and the
finite-dimensional stable limit identify the limit in $C(K)$.
\end{proof}

\begin{remark}
Uniform convergence of $g_r$ does not imply that the prelimit paths are
continuous if $H$ is not continuous near $u$. The continuity assumption in
the $C(K)$ assertion is therefore separate. No assertion of $C$- or
$D$-valued convergence is made for the full subcritical region $hA<1$.
\end{remark}

\section{Path representations with a rough spatial index}\label{sec:rough}

Where $h>\beta(t)$ the power kernel vanishes at the diagonal.
This permits integration by parts for a BV index and Young integration
for a H\"older index. Choose a finite source interval
$J=[\ell,d]$ and a compact observation interval $I\Subset(\ell,d)$, and set
$B(x)=M_\alpha((\ell,x])$. We take its c\`adl\`ag version. Sources to the
left of $\ell$, and the anchor, are handled by Lemma~\ref{lem:remote}.
Write
\[
 k(t,h;x)=\1_{\{x<t\}}e^{-\lambda(t-x)}(t-x)^{h-\beta(x)},\qquad
 \mathcal D=\{(t,h):\ell<t<d,\ 0<h<1,\ h>\beta(t)\}.
\]
No spatial derivative is required for the first representation.

\begin{proposition}[Continuous bounded-variation indices]\label{prop:BV}
Suppose $\beta$ is continuous and of bounded variation on $J$.
On compact subsets of $\mathcal D$, the local field has the pathwise formula
\begin{align}\label{eq:BVrep}
 \int_\ell^t k(t,h;x)\dd B(x)
 ={}&\int_\ell^t B(x)k(t,h;x)
       \left(\frac{h-\beta(x)}{t-x}-\lambda\right)\dd x\notag\\
 &+\int_{(\ell,t)} B(x)k(t,h;x)\log(t-x)\dd\beta(x).
\end{align}
The second integral is a Lebesgue--Stieltjes integral. The field and all its
$h$-derivatives are jointly continuous there. The formula gives a
modification of the multistable integral.
\end{proposition}

\begin{proof}
Put $q=h-\beta(t)$. On a compact subset of $\mathcal D$, $q$ has a positive
lower bound. Uniform continuity of $\beta$ gives
$h-\beta(x)\ge q_*/2>0$ sufficiently close to the diagonal. Away from it,
the continuous-BV chain rule gives
\begin{equation}\label{eq:BVchain}
 \dd_xk=k\left[\left(\lambda-\frac{h-\beta(x)}{t-x}\right)\dd x
                    -\log(t-x)\dd\beta(x)\right].
\end{equation}
The Lebesgue part of the variation up to the diagonal is
bounded by an integrable multiple of $y^{q_*/2-1}(1+|\log y|^m)$, and
the Stieltjes part by a bounded multiple of
$y^{q_*/2}(1+|\log y|^{m+1})\dd|D\beta|$. The same bounds apply to
every fixed logarithmic derivative. Since $k(t,h;t)=0$ and $B(\ell)=0$,
integration by parts proves \eqref{eq:BVrep}. Continuity follows by
splitting off a small diagonal strip, on which these bounds vanish
uniformly, and using dominated convergence elsewhere. Deterministic
Riemann sums converge both pathwise by integration by parts and in
probability by modular convergence, identifying the version.
\end{proof}

\subsection{Young integration and finite variation of order \texorpdfstring{$p$}{p}}

For $p\ge1$ let $V_p(f;J)=(\sup_\pi\sum_i|f(t_i)-f(t_{i-1})|^p)^{1/p}$.

\begin{lemma}[A quantitative variation estimate for small jumps]
\label{lem:smalljump-pvar}
Let $N$ be a Poisson random measure on $[0,T]\times\R$ with deterministic
compensator $\dd t\,\nu_t(\dd j)$, where each $\nu_t$ is symmetric.
Suppose that, for some $b<2$ and $C_0<\infty$, uniformly in $t$ and
$0<a\le1$,
\[
 \nu_t(\{|j|>a\})\le C_0a^{-b},\qquad
 \int_{|j|\le a}j^2\nu_t(\dd j)\le C_0a^{2-b}.
\]
For $0<\varepsilon\le1$, let
\[
 Z^\varepsilon(t)=\int_{(0,t]\times\{|j|\le\varepsilon\}}
                      j\,(N-\dd s\,\nu_s)(\dd s,\dd j).
\]
For every $\max(1,b)<p<2$ there is a constant $C=C(p,b,C_0)$ such that
\begin{equation}\label{eq:quantitative-small-pvar}
 \E V_p(Z^\varepsilon;[0,T])^p\le CT\varepsilon^{p-b}.
\end{equation}
In particular, the small-jump part tends to zero in $p$-variation in
probability. The estimate is uniform over families of compensators satisfying
the displayed bounds with the same constants.
\end{lemma}

\begin{proof}
For a c\`adl\`ag function $f$, start at $\tau_0=0$ and define successive
exit times from a ball of radius $a$ about $f(\tau_k)$. Write $N_a(f)$ for
the number of completed exits up to and including $T$. These times are finite in number
for fixed $a>0$, since a c\`adl\`ag function is regulated. At an exit,
$|f(\tau_{k+1})-f(\tau_k)|\ge a$, and within a greedy interval, values remain
within $a$ of its initial value. Hence every interval of an arbitrary
partition on which $|\Delta f|>2a$ contains a greedy exit time. Assigning
increments to dyadic size classes gives the deterministic bound
\begin{equation}\label{eq:greedy-pvar}
 V_p(f;[0,T])^p
 \le C_p\sum_{n\in\mathbb Z}2^{-np}N_{2^{-n}}(f).
\end{equation}
The half-open intervals $(\tau_k,\tau_{k+1}]$ ensure that a jump at a
partition endpoint is counted only once.

Apply this construction to $Z^\varepsilon$. For $a\le\varepsilon$ split
$Z^\varepsilon=S_a+J_a$, where $S_a$ retains marks $|j|\le a/4$, and
$J_a$ retains $a/4<|j|\le\varepsilon$. Symmetry makes the compensating
drift of $J_a$ zero. The number of completed greedy intervals containing a
$J_a$ jump is at most its Poisson jump count, whose expectation is at most
$CTa^{-b}$. On every remaining completed interval the increment of $S_a$
has magnitude at least $a$. The stopped increments of the square-integrable
martingale $S_a$, over all the greedy intervals, are orthogonal in $L^2$.
Consequently
\[
 a^2\E N_a^{\rm no\,large\,jump}
 \le \E\sum_k|S_a(\tau_{k+1}\wedge T)-S_a(\tau_k\wedge T)|^2
 \le \E[S_a]_T
 \le CTa^{2-b}.
\]
Here one first sums finitely many stopped intervals and then uses monotone
convergence. Thus
\begin{equation}\label{eq:exit-small}
 \E N_a(Z^\varepsilon)\le CTa^{-b},\qquad a\le\varepsilon.
\end{equation}
For $a\ge\varepsilon$ the same stopped-increment identity applied directly
to $Z^\varepsilon$ gives
\begin{equation}\label{eq:exit-large}
 \E N_a(Z^\varepsilon)
 \le a^{-2}\E[Z^\varepsilon]_T
 \le CT\varepsilon^{2-b}a^{-2}.
\end{equation}
Taking expectations in \eqref{eq:greedy-pvar}, and splitting its dyadic sum
at $a=\varepsilon$, gives
\[
 \E V_p(Z^\varepsilon)^p
 \le CT\left(
       \sum_{2^{-n}\le\varepsilon}2^{-n(p-b)}
       +\varepsilon^{2-b}
        \sum_{2^{-n}>\varepsilon}2^{-n(p-2)}\right)
 \le CT\varepsilon^{p-b}.
\]
The first sum converges because $p>b$, and the second because $p<2$.
\end{proof}

\begin{corollary}[Variation of the additive noise]
\label{lem:pvar}
For measurable $\alpha:J\to[a_J,b_J]\subset(0,2)$, the c\`adl\`ag additive
noise $B(t)=M_\alpha((\ell,t])$ has finite $p$-variation almost surely for
every $p>\max(1,b_J)$, simultaneously. Its small-mark part satisfies
\eqref{eq:quantitative-small-pvar} for $\max(1,b_J)<p<2$, with $T=|J|$.
\end{corollary}

\begin{proof}
The intensity $c(\alpha(t))|j|^{-1-\alpha(t)}\dd j$ satisfies the bounds of
Lemma~\ref{lem:smalljump-pvar}, uniformly on $J$. The compensated marks of
size at most one have finite $p$-variation by that lemma. The finitely many marks larger than one have a cumulative sum of bounded variation almost surely. Intersect the resulting events over rational
$p\in(\max(1,b_J),2)$ and use monotonicity of variation classes for the
remaining orders. A further countable intersection over rational source
intervals gives an event usable for all local representations.
\end{proof}

\begin{proposition}[Young representation]\label{prop:Young}
Suppose $1<a_J\le\alpha\le b_J<2$ on $J$, and
\begin{equation}\label{eq:Youngthreshold}
 \beta\in C^\gamma(J),\qquad 1-1/b_J<\gamma\le1.
\end{equation}
The local field on $\mathcal D$ has the pathwise representation
\begin{equation}\label{eq:Youngrep}
 \mathcal Y(t,h)=\int_J k(t,h;x)\dd B(x)
\end{equation}
as a Young integral. On one event of probability one it is jointly
continuous, is infinitely differentiable in $h$, and all these derivatives
are jointly continuous and obtained by inserting $\log^m(t-x)$ into
the kernel. It is a modification of the corresponding stochastic field.
\end{proposition}

\begin{proof}
On a compact subset of $\mathcal D$, factor the $m$th derivative as
\[
 \1_{\{x<t\}}e^{-\lambda y}y^{h-\beta(t)}\log^m y\,
       \exp\{(\beta(t)-\beta(x))\log y\},\qquad y=t-x.
\]
The first factor has uniformly bounded variation because its power is
bounded below by a positive constant. Extend the exponential factor by
one for $x\ge t$. It is uniformly $\eta$-H\"older for every
$\eta<\gamma$ because the exponent has modulus at most
$Cs^\gamma(1+|\log s|)$. To check this bound, separate pairs at distance
at most half their distance to $t$ from pairs that meet the diagonal
strip. In the latter case use
$|\beta(t)-\beta(x)|\le C|t-x|^\gamma$ directly.

Choose $p>b_J$ and $1-1/p<\eta_0<\eta_1<\gamma$. The kernels have
uniformly bounded $1/\eta_1$-variation. They are continuous in
$(t,h)$ in supremum norm, including across the moving diagonal, where
$y^{q_*/2}|\log y|^m\to0$. The interpolation inequality
\[
 V_{r_0}(f)\le(2\norm f_\infty)^{1-r_1/r_0}
                      V_{r_1}(f)^{r_1/r_0},\qquad r_1<r_0,
\]
then gives continuity in $1/\eta_0$-variation. Young's theorem
\cite{Young36}, Lemma~\ref{lem:pvar}, and $\eta_0+1/p>1$ construct
the integrals and prove joint continuity. Taylor expansion in this
variation norm proves the differentiation assertions.

For fixed parameters, deterministic left step approximations to the
continuous kernel converge uniformly, hence in the multistable modular.
Their stochastic integrals are the Young Riemann sums. The sums converge
in probability to the stochastic integral and pathwise to the Young
integral. Uniqueness of limits identifies the modification. A countable
compact exhaustion of $\mathcal D$ provides the common pathwise event.
\end{proof}

\subsection{A fractional-integral normal form}

For a constant fractional order $q>0$, put
\begin{equation}\label{eq:P}
 P(t,q)=\int_\ell^t(t-x)^q\dd B(x)
       =q\int_\ell^t(t-x)^{q-1}B(x)\dd x
       =\Gamma(q+1)I_{\ell+}^qB(t),
\end{equation}
where $I_{\ell+}^q$ is the left Riemann--Liouville integral.
For $\gamma=1$, $C^\gamma$ below means the Lipschitz class.

\begin{theorem}[Two-parameter H\"older normal form]
\label{thm:field-normal}
Suppose $\beta\in C^\gamma(J)$, $0<\gamma\le1$, and choose
$p>\max(1,b_J)$ with $\gamma+1/p>1$. Let $I\Subset J$ and let
$Q=[h_-,h_+]\Subset(0,1)$ be sufficiently small that
\[
 q_*:=\inf_{x\in J,\,h\in Q}(h-\beta(x))>0.
\]
With $\ell=\inf J$, the common-noise field has the representation
\begin{equation}\label{eq:field-normal}
 Y(t,h)=P(t,h-\beta(t))+\mathcal R(t,h),\qquad (t,h)\in I\times Q.
\end{equation}
On one event of probability one, the field $\mathcal R$ is infinitely
differentiable in $h$, and for every $m\ge0$,
\begin{equation}\label{eq:field-normal-norm}
 \sup_{h\in Q}\|\partial_h^m\mathcal R(\cdot,h)\|_{C^\gamma(I)}<\infty.
\end{equation}
The derivatives are jointly continuous. Equivalently, on smaller compact
order intervals, $h\mapsto\mathcal R(\cdot,h)$ is a smooth map into
$C^\gamma(I)$. When $\gamma=1$, this notation denotes the Lipschitz class.
These assertions hold on a common event for a countable local exhaustion of
the supercritical parameter domain.
\end{theorem}

\begin{proof}
Work on the event $V_p(B;J)<\infty$. The local difference in
\eqref{eq:field-normal} is the Young integral of
\[
 r(t,h,c;x)=\1_{\{x<t\}}
 \bigl(e^{-\lambda(t-x)}(t-x)^{h-\beta(x)}-(t-x)^{h-c}\bigr),
 \qquad c=\beta(t).
\]
It suffices to estimate distances below one. On source intervals
separated from $I$ the kernel is smooth in $(t,h,c)$ as a function with
values in the source variation space. Substituting $c=\beta(t)$ gives
a $C^\gamma$ contribution in $t$. For an interval $E$ of length at most $d$,
Young's inequality gives
\[
 \left|\int_E f\dd B\right|
 \le C\bigl(\|f\|_{\infty;E}+d^\gamma[f]_{\gamma;E}\bigr)V_p(B;E).
\]
For a BV kernel we also use the integration-by-parts bound
$C\|B\|_\infty(\|f\|_\infty+\Var f)$.

We record the kernel estimates for every $m\ge0$. On a diagonal annulus
$d\le t-x\le2d$, the local error obeys
\begin{equation}\label{eq:field-diagonal-annulus}
 \|\partial_h^m r(t,h,\beta(t);\cdot)\|_\infty
 +d^\gamma[\partial_h^m r(t,h,\beta(t);\cdot)]_\gamma
 \le C_m d^{q_*+\gamma}(1+|\log d|^{m+1}).
\end{equation}
To see this, write $y=t-x$ and $z=\beta(t)-\beta(x)$, so that the
undifferentiated expression is
$y^{h-\beta(t)}(e^{-\lambda y}e^{z\log y}-1)$ and $|z|\le Cd^\gamma$.
The partial derivatives with respect to the smooth variable $y$ and the
index variable $z$, combined with $\beta\in C^\gamma$, give the displayed
bound, with one additional logarithm for each $h$ derivative. The estimate also shows
that the diagonal error, extended by zero, is $C^\gamma$ in its source
variable.

For $s<t$, put $\delta=t-s$ and first freeze $c=\beta(s)$. Replacing this
by $\beta(t)$ costs at most
$C_m\|B\|_\infty\delta^\gamma$, since the $h$- and $c$-derivatives of
the power integral $P$ are uniformly bounded in the strictly positive order
range. On the source interval $[s-2\delta,t]$, use
\eqref{eq:field-diagonal-annulus} on successive annuli. The remaining
new-diagonal mismatch is a difference of two power kernels. Its $m$th
$h$-derivative has BV norm at most
\[
 C_m|\beta(t)-\beta(s)|\delta^{q_*}
           (1+|\log\delta|^{m+1}).
\]
Thus the near contribution is bounded by
$C_m(V_p(B)+\|B\|_\infty)
\delta^{q_*+\gamma}(1+|\log\delta|^{m+1})$.

On a far annulus $d\le s-x\le2d$, $d\ge2\delta$, differentiate in
$v\in[s,t]$ while keeping $h$ and $c$ fixed. Since
$|c-\beta(x)|\le Cd^\gamma$, the same two-variable calculation gives
\begin{equation}\label{eq:field-far-annulus}
 \|\partial_v\partial_h^m r(v,h,c;\cdot)\|_\infty
 +d^\gamma[\partial_v\partial_h^m r(v,h,c;\cdot)]_\gamma
 \le C_m d^{q_*+\gamma-1}(1+|\log d|^{m+2}).
\end{equation}
Consequently the far contribution is bounded by
\[
 C_mV_p(B)\delta\sum_{2^k\delta\le C_I}
             (2^k\delta)^{q_*+\gamma-1}
             (1+|\log(2^k\delta)|^{m+2}).
\]
This is $O_\omega(\delta^\gamma)$. Indeed, for $q_*+\gamma<1$ it is
$O(\delta^{q_*+\gamma}(1+|\log\delta|^{m+2}))$. At equality it is
$O(\delta(1+|\log\delta|^{m+3}))$, and for $q_*+\gamma>1$ it is $O(\delta)$.
The first two bounds are $O(\delta^\gamma)$ because $q_*>0$, and
$\gamma=1$ belongs only to the third case.

These estimates prove \eqref{eq:field-normal-norm} for the local field.
The remote part and the anchor are smooth in $(t,h)$, so they preserve it.
The Young representation already supplies all $h$-derivatives on a common
event. Integrating the $(m+1)$st derivative in $h$ shows continuity of the
$m$th derivative in the $C^\gamma$ norm. Iteration proves
the stated smoothness into that space.

To obtain a single event for all $(t,h)$, take rational source,
observation and order intervals. Intersect the events of finite $p$-variation and smooth remote fields over
this countable collection and rational admissible $p$. On each such event,
deterministic Young estimates construct the whole local field. Young sums
along fixed meshes are jointly measurable in $(\omega,t,h)$, and converge
pointwise to the constructed field. For each deterministic parameter they
also converge in probability to the multistable integral by modular
convergence of the kernel approximants. Continuous versions from two local
charts agree on a countable dense parameter set and hence throughout their
overlap. This supplies a jointly measurable common modification on the
supercritical domain.
\end{proof}

\begin{corollary}[Composition with a rough Hurst function]
\label{cor:rough-H-composition}
Under the preceding assumptions, suppose $H:I\to Q$ is
$\eta$-H\"older, $0<\eta\le1$, and put $\kappa=\min(\gamma,\eta)$.
Then
\[
 X(t)=P(t,H(t)-\beta(t))+R(t),\qquad R\in C^\kappa(I)
 \quad\hbox{almost surely}.
\]
For every $t_0\in I$, simultaneously,
\[
 |X(t)-X(t_0)-P(t,q(t_0))+P(t_0,q(t_0))|
 \le C(\omega)|t-t_0|^\kappa.
\]
For a continuous $H$ with a general modulus $\omega_H$, the same argument
gives a remainder modulus bounded by
$C(\omega)(|t-s|^\gamma+\omega_H(|t-s|))$.
\end{corollary}

\begin{proof}
Set $R(t)=\mathcal R(t,H(t))$. Split its increment into the increment in
$t$ at fixed $h$ and the increment in $h$ at fixed $t$. The first is bounded
by $C|t-s|^\gamma$ and the second by $C|H(t)-H(s)|$, by
\eqref{eq:field-normal-norm} for $m=0,1$. The same bound holds for
$q(t)-q(s)$, and the order derivative of $P$ is uniformly bounded. These
facts prove the displayed estimates.
\end{proof}

\begin{remark}[The remainder need not be differentiable]\label{rem:notC1}
Take $H\equiv h$ and $\beta(t)=\beta_0+c|t-u|^\gamma$ near $u$,
where $0<\gamma<1$ and $h>\beta$. Assume $c\ne0$ and the local Young condition. An atom $j\delta_x$ with
$\ell<x<u$, away from $u$,
contributes to the remainder the function
\[
 j\left(e^{-\lambda(t-x)}(t-x)^{h-\beta(x)}
                  -(t-x)^{h-\beta(t)}\right).
\]
Its nonsmooth leading increment is
$jc(u-x)^{h-\beta_0}\log(u-x)|t-u|^\gamma$, which is nonzero for
$u-x\ne1$. Thus it is not differentiable at $u$. This also rules out
almost-sure differentiability of the stochastic remainder at $u$. To see this, isolate
a finite-intensity Poisson region with locations away from $u$ and marks
in $[1,2]$. Conditioning on zero and on one atom, independently of the
remaining noise, would otherwise force almost every such one-atom
contribution to be $C^1$.
\end{remark}

\subsection{Comparison with an order frozen at one point}

\begin{proposition}[Comparison with a fixed fractional order]
\label{prop:fixedcomparison}
Assume the local Young condition \eqref{eq:Youngthreshold}, let
$H$ be locally Lipschitz, and suppose $q=H-\beta>0$.  With $P$ as in
\eqref{eq:P}, the path version may be chosen so that the following assertion holds simultaneously at every
interior point $t_0$.  Put $q_0=q(t_0)$ and
\[
 E_{t_0}(t)=X(t)-X(t_0)-P(t,q_0)+P(t_0,q_0).
\]
For every $\eta<\min\{1,q_0+\gamma\}$,
\begin{equation}\label{eq:sharpfreeze}
 E_{t_0}(t)=O_\omega(|t-t_0|^\eta),\qquad t\longrightarrow t_0.
\end{equation}
In particular, with $\sigma(t_0)=\min\{1,q(t_0)+\gamma\}$,
\begin{equation}\label{eq:sharptruncated}
 \min\{h_X(t_0),\sigma(t_0)\}
 =\min\{h_{P(\cdot,q(t_0))}(t_0),\sigma(t_0)\}.
\end{equation}
The constants can be chosen locally uniformly in $t_0$ whenever $\eta$
is strictly below the infimum of $\sigma$ on the compact interval in
question.
\end{proposition}

\begin{proof}
Work on a compact source and observation pair for which the joint Young
field and its order derivative are continuous, and on the common event
$V_p(B)<\infty$, where $p>b_J$ and $\gamma+1/p>1$.  The remote and anchor
fields are smooth in the observation variable and the order.  Since
$H$ is locally Lipschitz and the order derivative of the local field is bounded on
compact subsets of the strictly supercritical parameter domain,
\[
 Y(t,H(t))-Y(t,H(t_0))=O_\omega(|t-t_0|).
\]
It is therefore enough to freeze $H$ at $h_0=H(t_0)$ and consider
\[
 r_v(x)=\1_{\{x<v\}}
 \left(e^{-\lambda(v-x)}(v-x)^{h_0-\beta(x)}
                   -(v-x)^{q_0}\right).
\]
Writing $\delta=|t-t_0|$, we estimate
$\int(r_t-r_{t_0})\dd B$.  Split the source interval at
$t_0-2\delta$.  This works for both signs of $t-t_0$.

On the near interval, write $q_v=h_0-\beta(v)$ and decompose
\[
 r_v(x)=\1_{\{x<v\}}
 \left(e^{-\lambda(v-x)}(v-x)^{h_0-\beta(x)}
                         -(v-x)^{q_v}\right)
 +\1_{\{x<v\}}
 \left((v-x)^{q_v}-(v-x)^{q_0}\right).
\]
For $v=t$ or $v=t_0$, the first bracket is the proper diagonal error.
On an annulus $v-x\asymp d$, its supremum norm plus $d^\gamma$ times
its $\gamma$-H\"older seminorm is at most
\[
 C d^{q_v+\gamma}(1+|\log d|).
\]
The Young estimate and summation over $d\le C\delta$ bound its integral
by $C_\omega\delta^{q_0+\gamma}(1+|\log\delta|)$, because
$q_v-q_0=O(\delta^\gamma)$ and
$\delta^{q_v-q_0}$ is bounded uniformly as $\delta\downarrow0$.
The second bracket is a difference of two positive power kernels.
Its supremum norm and total variation on $0<v-x\le C\delta$ are
bounded by
\[
 C|q_v-q_0|\delta^{\min(q_v,q_0)}(1+|\log\delta|)
 \le C\delta^{q_0+\gamma}(1+|\log\delta|).
\]
Integration by parts against the bounded path $B$ gives the same
bound for this contribution.

On a far annulus $t_0-x\asymp d$, $d\ge2\delta$, let $v$ range
between $t_0$ and $t$.  Here $v-x\asymp d$ and
$|\beta(x)-\beta(t_0)|\le Cd^\gamma$.  Differentiation is only in
$v$, with $h_0$ and $\beta(t_0)$ fixed.  The mean-value theorem for
the index value and the H\"older bound in the source variable give
\[
 \|\partial_vr_v\|_\infty
       +d^\gamma[\partial_vr_v]_\gamma
 \le C d^{q_0+\gamma-1}(1+|\log d|^2).
\]
The exponent $q_0$ in this estimate follows from
$d^{\beta(t_0)-\beta(x)}\le\exp(Cd^\gamma|\log d|)$.
This factor is uniformly bounded on the small annuli.  The remaining
annuli are bounded away from the diagonal and contribute
$O_\omega(\delta)$.
The far Young integrals are consequently at most
\[
 C_\omega\delta\sum_{2^k\delta\le C_I}
          (2^k\delta)^{q_0+\gamma-1}
          (1+|\log(2^k\delta)|^2).
\]
For $q_0+\gamma<1$ this is
$O_\omega(\delta^{q_0+\gamma}(1+|\log\delta|^2))$. At equality it is
$O_\omega(\delta(1+|\log\delta|^3))$, and for $q_0+\gamma>1$ it is $O_\omega(\delta)$.  These estimates prove \eqref{eq:sharpfreeze}.
All estimates use the same finite-variation event and deterministic
compact H\"older bounds.  Countable compact exhaustion gives the
simultaneous assertion.  Equation~\eqref{eq:sharptruncated} follows
by the elementary stability of pointwise exponents below the regularity
of an additive error.
\end{proof}

\section{The critical path boundary for rough indices}\label{sec:M1}

Fix $u\in\R$, $A=\alpha(u)\in(1,2)$, and $h=H(u)=1/A$.
Write $\beta=1/\alpha$ and $q=H-\beta$.  Choose compact intervals
$J\Subset I$ around $u$, with
$1<a_I:=\inf_I\alpha\le b_I:=\sup_I\alpha<2$.
If $u\ne0$, take $I$ disjoint from the anchor $0$.
We impose one of the following conditions on the spatial index.
\begin{enumerate}[label=(\Alph*)]
\item\label{item:boundaryHolder}
$\beta\in C^\gamma(I)$ for some
$1-1/b_I<\gamma\le1$, where $C^1$ at this endpoint denotes the
Lipschitz class.
\item\label{item:boundaryBV}
$\beta$ is continuous and of bounded variation on $I$, and, with
$\mu=|D\beta|$,
\begin{equation}\label{eq:Dini}
 \omega_\mu(s)=\sup_{t\in J}\mu([t-s,t+s]\cap I),\qquad
 \int_0^{s_0}\omega_\mu(s)\frac{\dd s}{s}<\infty.
\end{equation}
The compact interval in this supremum may be enlarged slightly.
\end{enumerate}
Condition (A) imposes no bounded-variation assumption.  In both cases,
if $\omega_\beta$ is the uniform modulus of continuity on a slightly
smaller interval, then
\begin{equation}\label{eq:betaLog}
 \omega_\beta(s)|\log s|\longrightarrow0.
\end{equation}
For (B), this follows from the Dini condition and the inequality
$\omega_\beta(s)\le\omega_\mu(s)$.

We use the scalar $M_1$ topology on $D[-T,T]$.  A completed graph
contains the vertical segment between the left and right values at every
jump.  Its parametrizations traverse time in increasing order and each
vertical segment in the order of that jump.  The $M_1$ distance is the
infimum of the maximum uniform discrepancy of the time and value
coordinates over continuous ordered parametrizations of the two completed
graphs.  The $J_1$ topology instead uses increasing time changes of the
paths themselves.  The graph argument below uses only scalar $M_1$.

\begin{theorem}[Critical $M_1$ limit for a rough spatial index]\label{thm:M1}
Assume either (A) or (B), continuity of $H$ near $u$, and the profile limit \eqref{eq:profile}. Suppose
in addition that either
\begin{enumerate}[label=(\roman*)]
\item $q(u+s)\ge c|s|^h$ for all sufficiently small nonzero $s$, for
some $c>0$, or
\item $q\ge0$ near $u$, and the local uniform modulus of $H$ satisfies
\begin{equation}\label{eq:HLog}
 \omega_H(s)|\log s|\longrightarrow0\qquad(s\downarrow0).
\end{equation}
\end{enumerate}
Then $X$ has a local c\`adl\`ag modification and, for every $T<\infty$,
\begin{equation}\label{eq:M1limit}
 r^{-h}\{X(u+r\cdot)-X(u)\}
 \xrightarrow{\st}L_A+gD_u
 \quad\hbox{in }(D[-T,T],M_1).
\end{equation}
Here $L_A=L_{1/A,A}$ is the two-sided symmetric $A$-stable L\'evy
motion independent of $\F_M$.  At $u=0$, the derivative term vanishes
because $D_0=0$.  In case (i), the modification is
continuous near $u$, and \eqref{eq:M1limit} cannot hold in $J_1$.
In both cases,
\begin{equation}\label{eq:boundarypoint}
 h_X(u)=1/A\qquad\hbox{almost surely}.
\end{equation}
\end{theorem}

\begin{remark}
Every positive H\"older modulus for $H$ implies \eqref{eq:HLog}.
Condition (B) includes $\beta\in W^{1,m}_{\loc}$ for every fixed $m>1$,
because
$\omega_\mu(s)\le C s^{1-1/m}\norm{\beta'}_{L^m}$.
It also includes singular continuous variation measures satisfying
$\mu([t-s,t+s])\le Cs^\eta$ for some $\eta>0$.
A positive profile $g(v)>0$ for $v\ne0$ implies (i) if
$\beta(u+s)-\beta(u)=o(|s|^h)$.  In (ii), the sign condition is imposed on $q=H-\beta$.
\end{remark}

\begin{lemma}[The anchor at the base point]\label{lem:anchorzero}
Suppose $\beta$ is continuous at zero and $h=\beta(0)\in(0,1)$.
For sufficiently small $\delta,\eta>0$, put
\[
 A_\delta(z)=\int_{-\delta}^0
       e^{\lambda x}(-x)^{z-\beta(x)}M_\alpha(\dd x),
 \qquad |z-h|\le\eta.
\]
This field has a continuously differentiable version in $z$.
Its small-mark part converges to zero uniformly in $z$ almost surely
along a sequence of cutoffs.  Furthermore, for each fixed $R<\infty$,
\[
 \sup_{|z-h|\le Cr^h}
 \left|\int_{-rR}^0e^{\lambda x}
       (-x)^{z-\beta(x)}\log(-x)M_\alpha(\dd x)\right|
       \longrightarrow0
\]
in probability as $r\downarrow0$.
\end{lemma}

\begin{proof}
Shrink $\delta,\eta$ until $z-\beta(x)>-1/4$ throughout the indicated
rectangle, and put $a_0=\inf_{[-\delta,0]}\alpha>1$ and
$b_0=\sup_{[-\delta,0]}\alpha<2$.  For each $m\le2$, the squared deterministic kernel of
$\partial_z^m A_\delta$ is bounded by
$C|x|^{-1/2}(1+|\log|x||^4)$, integrable on $[-\delta,0]$.
The compensated small-mark noise has pointwise variance density bounded
by $C\varepsilon^{2-b_0}$.  The one-dimensional Sobolev inequality in
$z$, applied to the field and to its first derivative, therefore gives
\[
 \E\norm{A_\delta^{\le\varepsilon}}_{C^1([h-\eta,h+\eta])}^2
       \le C\varepsilon^{2-b_0}.
\]
Finite large-mark fields are smooth.  The estimate yields the stated
version and almost-sure convergence along a sequence.
For the shrinking-interval assertion, choose $1<\kappa<a_0$.
The modulars of the first and second parameter derivative kernels
on $[-rR,0]$ tend to zero uniformly for $|z-h|\le\eta$, after possibly
reducing $\eta$.  Their common bound is an integral of
$y^{a_0(h-\eta)-1}(1+|\log y|^{2b_0})$ over $0<y<rR$.
The modular moment estimate and the fundamental theorem of calculus
in $z$ now give convergence in $L^\kappa$ of the displayed supremum.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:M1}]
\par\medskip\noindent\emph{Source kernels and the path modification.}\enspace
Choose $p\in(b_I,2)$.  In case (A), choose it close enough to $b_I$ that
there is an $\eta$ satisfying
\[
 1-1/p<\eta<\gamma,
\]
and put $\rho=1/\eta$.  In case (B), put $\rho=1$.
Thus $1/p+1/\rho>1$ in both cases.
For $q(t)\ge0$, the positive source kernel can be written
\begin{equation}\label{eq:boundaryfactor}
 k_t(x)=\1_{\{x<t\}}e^{-\lambda(t-x)}(t-x)^{q(t)}a_t(x),\qquad
 a_t(x)=\exp\{(\beta(t)-\beta(x))\log(t-x)\}.
\end{equation}
Extend $a_t$ by one for $x\ge t$.  At the diagonal assign $k_t(t)=1$
when $q(t)=0$, and $k_t(t)=0$ when $q(t)>0$.  These are the source
left limits.  All path integrals in this proof use the forward convention
determined by these values, so a noise atom at $x=t$ is
assigned weight one exactly when $q(t)=0$.

In case (A), $a_t$ is uniformly $\eta$-H\"older.  Indeed, write
$\psi_t(x)=(\beta(t)-\beta(x))\log(t-x)$ on $x<t$ and zero otherwise.
For $d=|x-y|$, if one of $x,y$ is within $2d$ of $t$, then
\[
 |\psi_t(x)-\psi_t(y)|\le C d^\gamma(1+|\log d|).
\]
Otherwise both points are on the same side of the diagonal.  On its
left, split the difference into a difference of $\beta$ and a difference
of logarithms.  With $s=\min(t-x,t-y)>2d$, their respective bounds are
$Cd^\gamma|\log s|$ and $Cd s^{\gamma-1}$.  Combining the two estimates gives the desired bound.  Exponentiation preserves the estimate because $\psi_t$ is
uniformly bounded.  The first factor in \eqref{eq:boundaryfactor} has
uniformly bounded variation, including its possible diagonal jump.
The variation product inequality therefore gives
\begin{equation}\label{eq:rowVariation}
 \sup_{t\in J}\bigl(\norm{k_t}_\infty+V_\rho(k_t;I)\bigr)<\infty.
\end{equation}

For case (B), the Dini condition gives
\begin{equation}\label{eq:Diniconseq}
 \omega_\mu(s)|\log s|\longrightarrow0,\qquad
 \sup_{t\in J}\int_{0<|x-t|\le s}|\log|x-t||\mu(\dd x)
 \longrightarrow0.
\end{equation}
The second assertion follows by integration by layers from
$\omega_\mu(s)\log(1/s)+\int_0^s\omega_\mu(y)\dd y/y$.
The continuous-BV chain rule gives the uniform variation bound
\begin{align*}
 C\int_0^{s_0}y^{q(t)}\left(\lambda+\frac{q(t)}y\right)\dd y
 +C\int_0^{s_0}\omega_\mu(y)\frac{\dd y}y
 +C\int_{(t-s_0,t)}|\log(t-x)|\mu(\dd x).
\end{align*}
The contribution of the first integral is uniformly bounded for
$q(t)\ge0$.  This proves \eqref{eq:rowVariation} with $\rho=1$.

For a finite atomic integrator $Z$, use the specified source values and set
\[
 \mathcal I_f(Z)=\sum_x f(x)\Delta Z(x).
\]
The discrete Young inequality applied to the ordered atom locations gives
\begin{equation}\label{eq:atomicYoung}
 |\mathcal I_f(Z)|
 \le C_{p,\rho}\bigl(\norm f_\infty+V_\rho(f)\bigr)V_p(Z).
\end{equation}
The sequence of specified kernel values has variation no larger than
that of the kernel itself.  We define the full path integral as the limit
of these finite symmetric Poisson sums.  At a common jump, the source
left limit used in the sum gives the forward integral convention.
Apply \eqref{eq:atomicYoung} to differences of finite symmetric Poisson
truncations.  Lemma~\ref{lem:smalljump-pvar} bounds a band of marks
$\varepsilon'<|j|\le\varepsilon$ by the same estimate as all marks
$|j|\le\varepsilon$.  Consequently these integrals are uniformly Cauchy
in probability over $t\in J$, and their small-mark limit satisfies
\begin{equation}\label{eq:smallUniformField}
 \E\sup_{t\in J}|X^{\le\varepsilon}_{\mathrm{moving,local}}(t)|^p
 \le C\varepsilon^{p-b_I}.
\end{equation}
For $u\ne0$, local anchor kernels have bounded source variation norms
of the required order, uniformly over a compact interval of Hurst
parameters, and satisfy the same bound.  At $u=0$ their source kernels
may be unbounded. Lemma~\ref{lem:anchorzero} instead gives uniform
$C^1$ control in the Hurst parameter.  The continuity of $H$ then
supplies uniform convergence of their compositions with $H$.

Finite Poisson truncations have c\`adl\`ag paths under (ii).  At a mark
location $x$ with $q(x)=0$, its kernel weight tends to one from the right, by
$(H(x+s)-H(x))\log s\to0$.  Under (i), every mark location has
$q(x)>0$ almost surely, so the finite truncations are continuous.
The estimates just established give uniform convergence almost surely
along a sufficiently fast sequence of cutoffs.  The limit
is a modification of the stochastic integral.  At every fixed
deterministic $t$, the noise has no atom at $t$ almost surely, so the
diagonal convention does not affect the stochastic integral. Symmetric
Poisson truncation converges to it in probability.
Adding the remote and anchor fields establishes the asserted path
modification.  Their composition with the continuous function $H$ is
continuous.

\par\medskip\noindent\emph{The rescaled near noise.}\enspace
Fix $R>T+1$, put $W_r=[u-rR,u+rR]$, and define
$M_r(\dd z)=r^{-h}M_\alpha(u+r\dd z)$ on $[-R,R]$.  Its Poisson
intensity is
\begin{equation}\label{eq:scaledLevy}
 c(\alpha(u+rz))r^{1-\alpha(u+rz)/A}
                  |j|^{-1-\alpha(u+rz)}\dd z\dd j.
\end{equation}
Equation \eqref{eq:betaLog} gives
$\sup_{|z|\le R}|\alpha(u+rz)-A||\log r|\to0$.
Consequently the intensity factors in \eqref{eq:scaledLevy} are
uniformly bounded, and, on $|j|>\varepsilon$, the intensities converge
in total variation to $c(A)|j|^{-1-A}\dd z\dd j$.

The moving near increment is
\begin{align}
 N_r(v)&=\int_{-R}^R(w_r(v,z)-w_r(0,z))M_r(\dd z),\notag\\
 w_r(v,z)&=\1_{\{z<v\}}e^{-\lambda r(v-z)}
       [r(v-z)]^{H(u+rv)-\beta(u+rz)}.\label{eq:nearweights}
\end{align}
The diagonal convention in \eqref{eq:boundaryfactor} gives the right-continuous time version.
The source variation estimate has the rescaled form
\begin{equation}\label{eq:rowRescaled}
 \sup_{r\text{ small},\ |v|\le T}
 \bigl(\norm{w_r(v,\cdot)}_\infty+
       V_\rho(w_r(v,\cdot);[-R,R])\bigr)<\infty.
\end{equation}
Indeed $w_r(v,z)=k_{u+rv}(u+rz)$, including the value prescribed
at the diagonal. Restriction to $W_r$ can only decrease variation,
and an increasing affine change of variable preserves it. Thus
\eqref{eq:rowVariation} gives \eqref{eq:rowRescaled} in both cases.

By \eqref{eq:atomicYoung} and Lemma~\ref{lem:smalljump-pvar},
\begin{equation}\label{eq:smallNear}
 \sup_{r\text{ small}}
 \E\norm{N_r^{\le\varepsilon}}_\infty^p
 \le C_R\varepsilon^{p-b_I}.
\end{equation}
Thus the small marks can be removed uniformly in probability.  Couple
the finite large-mark configurations by their total variation convergence.
The limiting locations are distinct and avoid $-T,0,T$ almost surely.
For one such atom at $z\ne0$, put $q_{z,r}=q(u+rz)$.

In case (ii), write $s=r(v-z)>0$.  The mean-value theorem, the
inequality $H(u+rv)-\beta(u+rz)\ge-\omega_\beta(s)$, and $q_{z,r}\ge0$
give
\begin{equation}\label{eq:rampcomparison}
 \left|s^{H(u+rv)-\beta(u+rz)}-s^{q_{z,r}}\right|
 \le \omega_H(s)|\log s|
                 \exp\{\omega_\beta(s)|\log s|\}.
\end{equation}
Its right side tends to zero uniformly for $0<s\le r(R+T)$ by
\eqref{eq:betaLog} and \eqref{eq:HLog}.  Moreover,
$q_{z,r}|\log r|\to0$.  The frozen power is a monotone ramp when
$q_{z,r}>0$ and a step when $q_{z,r}=0$. In either case it converges in scalar $M_1$
to $\1_{[z,\infty)}$.

In case (i), let $e_r(v,z)=H(u+rv)-\beta(u+rz)$ denote the
exponent at the atom $z$. Its variation in $v$ is given by
\[
 e_r(v,z)-q_{z,r}=r^h\{g_r(v)-g_r(z)\},\qquad
 q_{z,r}\ge cr^h|z|^h .
\]
For each fixed $z\ne0$, local uniform convergence and continuity of
$g$ therefore give
\[
 \lim_{\delta\downarrow0}\limsup_{r\downarrow0}
 \sup_{|v-z|\le\delta}
 \left|\frac{e_r(v,z)}{q_{z,r}}-1\right|=0.
\]
The elementary bound
\[
 \sup_{0\le a\le1}|a^\theta-a|\le C|\theta-1|
 \quad (1/2\le\theta\le3/2)
\]
therefore gives the same approximation by a monotone frozen ramp.
Away from $z$, convergence to the step is uniform by
\eqref{eq:betaLog}.  Tempering changes these conclusions by $o(1)$.

For a finite sum, choose disjoint shrinking intervals around the distinct
limiting jump times.
Outside these intervals convergence is uniform.  On each interval there is one limiting jump. Up to an error tending uniformly to zero, its
approximating contribution is monotone between the two endpoint values.
Parametrize that monotone graph and the corresponding limiting vertical
segment in the same order.  The time coordinates differ by at most the
interval length, and the value coordinates by a quantity tending to zero.
Concatenating these parametrizations proves the assertion for the finite
sum.  Negative marks give downward parametrizations and cause no change
in this construction.  Removal of the cutoff by \eqref{eq:smallNear}
and the corresponding estimate for stable noise yields
\begin{equation}\label{eq:nearM1}
 N_r\Rightarrow L_A\quad\hbox{in }M_1.
\end{equation}
The near anchor correction is uniformly negligible.  Its normalized
parameter change is bounded by $\norm{g_r}_\infty$.  If $u\ne0$, its
derivative kernel is bounded on $W_r$, and its stochastic integral
converges to zero uniformly over the shrinking parameter interval by
the modular estimate and one further parameter derivative.  If $u=0$,
the same assertion is precisely the shrinking-interval conclusion of
Lemma~\ref{lem:anchorzero}.

\par\medskip\noindent\emph{The far increment and the derivative term.}\enspace
Localize first to a fixed interval with $\inf\alpha>\kappa>1$.
The fixed remote field is smooth in $(t,h')$.  Put
$E_r=I\setminus W_r$, $q_0(x)=h-\beta(x)$, and let $C_r$ be the
normalized frozen increment over $E_r$.  Only $x<u-rR$ contributes.
For $x=u+rz$ and $y=v-z>1$, the kernel of $\partial_v C_r(v)$ is
\[
 r^{-\beta(x)}e^{-\lambda ry}y^{q_0(x)-1}
                    (q_0(x)-\lambda ry).
\]
Its modular is exactly
\begin{equation}\label{eq:farmodular}
 \int e^{-\lambda\alpha(u+rz)ry}
 y^{-1-\alpha(u+rz)(1-h)}
 |q_0(u+rz)-\lambda ry|^{\alpha(u+rz)}\dd z.
\end{equation}
The integrand is bounded by
$C(1+|z|)^{-1-a_I(1-h)}$, uniformly in $v\in[-T,T]$, and tends to
zero pointwise.  The modular moment estimate and Minkowski's inequality
therefore give
\begin{equation}\label{eq:farvanish}
 \big\|\norm{C_r}_\infty\big\|_{L^\kappa(\Omega)}\longrightarrow0.
\end{equation}

For the far derivative field
$D_r(t,h')=\int_{E_r}\partial_hK(t,h';x)M_\alpha(\dd x)$,
let $|h'-h|\le Q_r=Cr^h$ and $|t-u|\le Tr$.
Scaling as in \eqref{eq:farmodular}, with the logarithmic factors retained,
gives
\begin{align}
 \sup\|r\partial_tD_r(t,h')\|_\kappa
          &\le Cr^h(1+|\log r|),\notag\\
 \sup\|r\partial_t\partial_hD_r(t,h')\|_\kappa
          &\le Cr^h(1+|\log r|)^2,\label{eq:Drestimates}\\
 \sup_{|h'-h|\le Q_r}\|\partial_hD_r(u,h')\|_\kappa&\le C.\notag
\end{align}
After division by the displayed factors, an integrable modular envelope is
\[
 C(1+|z|)^{-1-a_I(1-h)/2}
           (1+\log(2+|z|))^{2b_I}.
\]
The factor $r^{h'-h}$ is uniformly bounded because
$Q_r|\log r|\to0$.  The last estimate follows from the integrability
of the second parameter derivative at $u$.  At $u=0$, one has
$D_r(0,h')=0$ identically because $K(0,h';x)=0$.
The elementary two-parameter identity
\begin{align*}
 D_r(t,h')-D_r(u,h)
 ={}&\int_u^t\partial_tD_r(s,h)\dd s
       +\int_h^{h'}\partial_hD_r(u,z)\dd z\\
    &+\int_u^t\int_h^{h'}\partial_t\partial_hD_r(s,z)\dd z\dd s
\end{align*}
and Minkowski's inequality show that
\[
 \left\|\sup_{v,h'}
 |D_r(u+rv,h')-D_r(u,h)|\right\|_\kappa\longrightarrow0.
\]
The omitted derivative integral on $W_r$ tends to zero by modular
convergence.  Restoring the remote derivative proves uniform convergence
in probability of the far parameter contribution to $gD_u$.

For stable convergence, fix $\delta>0$.  For small $r$, the near noise
is independent of the noise outside $(u-\delta,u+\delta)$.  Approximate
a bounded $\F_M$-measurable random variable by its conditional expectation
on this outside-noise sigma field.  These approximations converge in
$L^1$ as $\delta\downarrow0$, because the fixed point $u$ carries no
noise atom.  First let $r\downarrow0$ and then $\delta\downarrow0$.
This upgrades \eqref{eq:nearM1} to mixing convergence and yields the
joint limit with $D_u$.  Addition of a uniformly convergent continuous
function is continuous in scalar $M_1$, proving \eqref{eq:M1limit}.
Since continuous paths form a $J_1$-closed subset of $D$, the jumps of the limit preclude $J_1$ convergence in case (i).

To prove \eqref{eq:boundarypoint}, choose
$1<\kappa<a_I$ and retain the variation order $p>b_I$ above.
The cumulative near noise has uniformly bounded $\kappa$th moment of
its $p$-variation.  Indeed, Lemma~\ref{lem:smalljump-pvar} controls marks of
size at most one in $L^p$, and the total variation of the finitely many
larger marks has a uniformly bounded $\kappa$th moment since
$\kappa<a_I$.  Thus \eqref{eq:atomicYoung}, \eqref{eq:rowRescaled},
\eqref{eq:farmodular}, and \eqref{eq:Drestimates} give a uniform
$L^\kappa$ bound for the normalized local increment supremum.
The anchor estimates, including Lemma~\ref{lem:anchorzero} at zero,
have the same required moment bound.  The fixed remote part has a
pathwise finite bound after division by
$r^h$, using the bounded critical profile and smoothness in $(t,h')$.
Markov's inequality and Borel--Cantelli on $r_n=2^{-n}$ imply, for
every $\varepsilon>0$,
\[
 \sup_{|t-u|\le r_n}|X(t)-X(u)|
             =O_\omega(r_n^{h-\varepsilon}).
\]
Hence $h_X(u)\ge h$.  For fixed $v\ne0$, the limiting variable
$L_A(v)+g(v)D_u$ has no atom at zero, by independence and the stable
density. On the event $\{h_X(u)>h\}$, the normalized increment tends to
zero, since polynomial terms of positive degree also vanish after this normalization when
$h<1$.  For each $\eta>0$, that event has probability at most
$\liminf_r\PP(|r^{-h}(X(u+rv)-X(u))|\le\eta)$, and Portmanteau
bounds this by $\PP(|L_A(v)+g(v)D_u|\le\eta)$.  Letting
$\eta\downarrow0$ proves the reverse inequality.

\end{proof}

\subsection{Continuity of the Hurst function alone is insufficient}

\begin{proposition}\label{prop:counterexample}
For every $A\in(1,2)$ there is a continuous $H$, with constant
$\alpha\equiv A$, $H(1)=h=1/A$, and $H(t)>h$ for $t\ne1$ near $1$,
such that $g_r\to c(-v)_+^h$ uniformly on compact intervals, while the
normalized processes are not $M_1$-tight on $[-3,3]$. The process has
continuous paths near $1$ and $h_X(1)=h$ almost surely.
\end{proposition}

\begin{proof}
Let $r_n=4^{-n}$, $a_n=r_n^{2h}$, $b_n=a_n^2$, and
$\ell_n=\exp(-1/a_n)$. On $[1.2r_n,1.8r_n]$ inside each disjoint
shell $[r_n,2r_n]$, let $q(1+s)=H(1+s)-h$ alternate continuously between
$b_n$ and $a_n$ with period $\ell_n$ and with flat low and high
plateaus of fixed positive relative length. Interpolate at the edges
to the baseline $s^{2h}$, maintaining $0<q(1+s)\le Cs^{2h}$.
For $s<0$ take $q(1+s)=c|s|^h$, and set $q(1)=0$. Shrink the
neighborhood to keep $H<1$. This gives the stated uniform profile.
The fixed-window variation argument above constructs continuous paths,
as $q>0$ at every random mark. The boundary exponent proof uses only
bounded critical profiles and $q\ge0$ for its lower bound, so it still
applies. The upper bound follows from Theorem~\ref{thm:tangent}.

At scale $r_n$, the rescaled noise is exactly $A$-stable. Fix a
window $[-R,R]$ with $R>4$. For a fixed small cutoff $\varepsilon$, the event
that there is precisely one mark larger than $\varepsilon$ in absolute
value, with size in $[1,2]$ and location in $[1.3,1.7]$, has positive
probability independent of $n$. After its physical time, choose three
low/high/low plateau points at distances between $\ell_n$ and
$C\ell_n$. Its responses converge to
\[
 j,\qquad e^{-1}j,\qquad j,
\]
because $\ell_n^{b_n}\to1$ and $\ell_n^{a_n}=e^{-1}$.
The three rescaled times lie in an interval of length
$C\ell_n/r_n\to0$. By \eqref{eq:smallNear}, choose $\varepsilon$ so that the supremum
of the small-mark term is less than $(1-e^{-1})/8$ with probability at
least $1/2$. This event is independent of the specified large-mark
configuration, whose probability is a fixed $p_\varepsilon>0$.
The far and anchor errors tend uniformly to zero in probability on the
positive inner shell, where $g=0$. The three events therefore occur
together with probability at least $p_\varepsilon/2-o(1)$. Hence, with probability bounded away from zero, the distance of
the middle value from the segment joining the other two is bounded
below by a positive constant. This violates the $M_1$ oscillation
tightness criterion. The constructed $H$ violates \eqref{eq:HLog} because its oscillations have
size $a_n$ at distances comparable to $\ell_n$, and
$a_n|\log\ell_n|=1$.
\end{proof}

\section{Pointwise exponents and the local spectrum}\label{sec:spectrum}

For a locally bounded function $f$, $h_f(t)$ denotes the supremum of
$s\ge0$ for which $f(t+v)-P(v)=O(|v|^s)$ with a polynomial $P$ of
degree less than $s$. At a jump we set $h_f(t)=0$. Define
\begin{align}
 E_f(s)&=\{t:h_f(t)=s\},\notag\\
 d_f(s,u)&=\lim_{\rho\downarrow0}\dimH(E_f(s)\cap(u-\rho,u+\rho)),
                                                        \label{eq:exactspec}\\
 \overline d_f(s,u)&=\lim_{\varepsilon\downarrow0}\lim_{\rho\downarrow0}
 \dimH\{t\in(u-\rho,u+\rho):|h_f(t)-s|<\varepsilon\}.
                                                        \label{eq:windowspec}
\end{align}
We use $\dimH\varnothing=-\infty$. The two definitions distinguish an
exact level from exponents approaching that level.

The comparison with a fractional integral uses the exponents of $B$ and
of its ordinary primitive. For the independent-increments multistable
motion with differentiable index, see \cite{LGV20}. The Poisson estimates
in Appendix~\ref{app:Poisson} give the following bounds and level-set
dimensions for continuous $\alpha$.

\begin{proposition}[Additive-noise geometry]\label{prop:noisegeometry}
Let $\alpha$ be continuous on an open interval with values in $(1,2)$,
let $B$ be its additive noise, and let $J_B(t)=\int_\ell^tB(x)\dd x$.
On one event of probability one, simultaneously at all interior points,
\begin{equation}\label{eq:primitivebound}
 h_B(t)\le\beta(t),\qquad h_{J_B}(t)\le1+\beta(t).
\end{equation}
On a nondegenerate compact interval $I$, put $b_I=\sup_I\alpha$. For
$0\le\kappa<1/b_I$, the set
\[
 \mathcal O_\kappa(I)=
 \{t\in I:h_B(t)\le\kappa,\ h_{J_B}(t)>h_B(t)+1\}
\]
has dimension at most $\max(0,2b_I\kappa-1)$, and is empty if
$2b_I\kappa<1$. Moreover,
\begin{equation}\label{eq:sublevel}
 \dimH\{t\in I:h_B(t)\le\kappa\}\le b_I\kappa.
\end{equation}
For every continuous $\eta:I\to(0,\infty)$ with
$\alpha(t)\eta(t)<1$ throughout $I$,
\begin{equation}\label{eq:variablelevel}
 \dimH\{t\in I:h_B(t)=\eta(t)\}
       =\sup_{t\in I}\alpha(t)\eta(t).
\end{equation}
One may use compact intervals contained in a slightly larger open
interval.
\end{proposition}

\begin{lemma}[Fractional integration at an interior point]\label{lem:frac}
Let $f$ be bounded and measurable on $[\ell,d]$ and $t\in(\ell,d)$.
For $\eta>0$, its left fractional integral satisfies
$h_{I_{\ell+}^\eta f}(t)\ge h_f(t)+\eta$. Consequently, for
$0<q<1$,
\begin{equation}\label{eq:fracsandwich}
 h_B(t)+q\le h_{I_{\ell+}^qB}(t)
                \le h_{J_B}(t)-1+q.
\end{equation}
If $h_{J_B}(t)=h_B(t)+1$, equality holds on both sides.
\end{lemma}

\begin{proof}
Fix $t$ and an exponent
$0<\sigma<h_f(t)$, and choose a local polynomial $P$ such that
$|f(x)-P(x-t)|\le C|x-t|^\sigma$ near $t$.
Let a smooth cutoff $\chi$ equal one near $t$, with support in
$(\ell,d)$.  The fractional integrals of $\chi P$ and of
$(1-\chi)f$ are smooth near $t$. For the first term, derivatives act on
the smooth compactly supported factor. For the second, the source is
separated from the observation point.  It is enough to
treat $r(x)=\chi(x)(f(x)-P(x-t))$.

Write $a=\sigma+\eta$, choose $\sigma$ so that $a$ is not an
integer, and put $m=\lfloor a\rfloor$.  The coefficients
\[
 c_k=\frac1{\Gamma(\eta)k!}
       \int_\ell^t
       \left.\partial_v^k(v-x)^{\eta-1}\right|_{v=t}r(x)\dd x,
 \qquad 0\le k\le m,
\]
are finite because $|r(x)|\le C|x-t|^\sigma$ and $k<a$.
For $v=t+z$ put $\delta=|z|$.  On the source region $x<t-2\delta$,
Taylor's theorem bounds the error after subtracting
$\sum_{k=0}^m c_kz^k$ by a constant times
\[
 \delta^{m+1}\int_{2\delta}^{C}
                    y^{a-m-2}\dd y
 \le C\delta^a.
\]
The actual near-source integral is at most
$C\delta^\sigma\int_0^{3\delta}y^{\eta-1}\dd y
\le C\delta^a$.  The omitted near-source portion of each Taylor
coefficient is bounded by
$C\delta^k\int_0^{2\delta}y^{a-k-1}\dd y
\le C\delta^a$.  These estimates hold for either sign of $z$.
Thus $h_{I_{\ell+}^\eta f}(t)\ge\sigma+\eta$.
Letting $\sigma\uparrow h_f(t)$ proves the assertion when $h_f(t)>0$.
If $h_f(t)=0$, use $r=\chi f$ and the boundedness of $f$ in the
same calculation with $\sigma=0$ for noninteger $\eta$. For an
integer $\eta=n\ge1$, take $m=n-1$. The kernel on the far interval
is polynomial of degree $n-1$, so its Taylor remainder vanishes.
The near integral and the omitted coefficient terms are $O(\delta^n)$.
The same argument treats arbitrarily large $\sigma$ when $h_f(t)=\infty$.

For $0<q<1$, the lower inequality in \eqref{eq:fracsandwich} is
the result just proved.  Fubini's theorem and the beta integral give
$I_{\ell+}^{1-q}I_{\ell+}^qB=I_{\ell+}^1B=J_B$.
Applying the lower bound to $I_{\ell+}^qB$ with order $1-q$ gives
$h_{J_B}(t)\ge h_{I_{\ell+}^qB}(t)+1-q$, which is the upper
inequality.  Equality follows when $h_{J_B}(t)=h_B(t)+1$.
The localization used above requires an interior point $t$.
\end{proof}

We call $t$ a cusp point of $B$ when
$h_{J_B}(t)=h_B(t)+1$, and a noncusp point otherwise.

\begin{proposition}[A comparison adapted to the noise exponent]
\label{prop:interpolatedcomparison}
Under the hypotheses of Proposition~\ref{prop:fixedcomparison}, put
\[
 \kappa_\gamma(t)=1-\alpha(t)(1-\gamma)>0.
\]
On the same event as in Proposition~\ref{prop:fixedcomparison},
simultaneously at every interior point $t_0$, the error in that
proposition satisfies
\begin{equation}\label{eq:interpolatederror}
 h_{E_{t_0}}(t_0)\ge
 \min\{1,q(t_0)+\gamma+\kappa_\gamma(t_0)h_B(t_0)\}.
\end{equation}
\end{proposition}

\begin{proof}
For $\gamma=1$, Proposition~\ref{prop:fixedcomparison} already gives
the assertion.  Suppose $\gamma<1$.  Write $q_0=q(t_0)$,
$\delta=|t-t_0|$, and $h_*=h_B(t_0)$.
At a nonjump point with $h_*>0$, fix $0<\eta<h_*$.  By
Proposition~\ref{prop:noisegeometry}, $h_*\le\beta(t_0)<1$, so pointwise H\"older regularity therefore means
\[
 |B(x)-B(t_0)|\le C_\omega|x-t_0|^\eta
\]
near $t_0$.  When $h_*=0$, including at jump points, use $\eta=0$
and the local boundedness of $B$ instead.

Choose a small source interval $J$ about $t_0$ and numbers
\[
 \sup_J\alpha<p<p'<\frac1{1-\gamma},\qquad
 \vartheta=1-\frac p{p'}>0.
\]
For every interval $E\subset J$, the elementary variation
interpolation inequality is
\begin{equation}\label{eq:Bvariationinterpolation}
 V_{p'}(B;E)
 \le (\mathop{\rm osc}_E B)^\vartheta
                         V_p(B;E)^{1-\vartheta}.
\end{equation}
Indeed, in any partition, bound each increment to the power $p'-p$
by the oscillation to that power and sum the remaining $p$th powers.
On a far annulus at distance $d$ from $t_0$, this yields
$V_{p'}(B;E)\le C_\omega d^{\eta\vartheta}$.
On every near interval contained in
$[t_0-C\delta,t_0+C\delta]$, it gives
$V_{p'}(B;E)\le C_\omega\delta^{\eta\vartheta}$.

Repeat the proof of Proposition~\ref{prop:fixedcomparison} using
Young integration with $p'$ in
place of $p$.  The proper near-diagonal error is now bounded by
\[
 C_\omega\delta^{q_0+\gamma+\eta\vartheta}
                    (1+|\log\delta|).
\]
For the BV difference of powers, integration by parts may use
$B-B(t_0)$, whose supremum norm on the near interval is
$O_\omega(\delta^\eta)$.  This contribution is bounded by
$C_\omega\delta^{q_0+\gamma+\eta}(1+|\log\delta|)$,
which is no larger for small $\delta$.  The far contribution is
bounded by
\[
 C_\omega\delta\sum_{2^k\delta\le C_I}
 (2^k\delta)^{q_0+\gamma+\eta\vartheta-1}
                    (1+|\log(2^k\delta)|^2).
\]
As before, this gives every exponent strictly below
$\min\{1,q_0+\gamma+\eta\vartheta\}$.

For fixed $q_0$, contributions outside a source neighborhood of
$t_0$ are locally Lipschitz after composition with $H$.  Changing the lower
endpoint in $P(\cdot,q_0)$ also changes it by a smooth function near
$t_0$.  We may therefore shrink $J$ to $t_0$, let
$p\downarrow\alpha(t_0)$ and $p'\uparrow1/(1-\gamma)$, and then
let $\eta\uparrow h_*$ when $h_*>0$.  The limiting value of
$\vartheta$ is $\kappa_\gamma(t_0)$.  This proves
\eqref{eq:interpolatederror}.

For the common event, take all rational source intervals and rational
orders $p>\sup_J\alpha$ in the finite-variation assertion, and then
all rational $p'$ with $p<p'<1/(1-\gamma)$.  The pointwise
H\"older estimates apply to each fixed path on this event.  Rational compact exhaustion and localization thus make
the preceding reasoning simultaneous at every $t_0$.
\end{proof}

\begin{theorem}[Spectral transfer for a H\"older index]
\label{thm:spectrum}
Let $u$ be fixed.  On a neighborhood of $u$, suppose
$\beta\in C^\gamma$, $0<\gamma\le1$, and
$\gamma>1-1/\sup\alpha$.  Suppose that $H$ is continuous,
$H$ is locally Lipschitz off $u$, and
\[
 q(t)=H(t)-\beta(t)>0\quad(t\ne u),\qquad q(u)\ge0.
\]
Use the continuous path version that agrees with the stochastic
integral at $u$.  Put
$h=H(u)$, $A=\alpha(u)$, and $q_0=h-1/A$.  Then, almost surely,
\begin{equation}\label{eq:partialspectrum}
 d_X(s,u)=A(s-q_0),\qquad
 q_0<s<\min\left\{h,q_0+\frac{\gamma}{A(1-\gamma)}\right\},
\end{equation}
where the quotient is interpreted as $+\infty$ for $\gamma=1$.
In particular, $\gamma\ge1/2$ gives the whole open interior
$q_0<s<h$.

If
\begin{equation}\label{eq:allpointthreshold}
 \gamma>\frac{1+\beta(u)}3,
\end{equation}
then, on a sufficiently small punctured neighborhood, the actual
exponent equals the frozen fractional-integral exponent at every point.
Consequently,
\begin{equation}\label{eq:pointbounds}
 q(t)+h_B(t)\le h_X(t)\le H(t),
\end{equation}
and $h_X(t)=q(t)+h_B(t)$ whenever
$h_{J_B}(t)=h_B(t)+1$.
If in addition $h_X(u)\in[q_0,h]$ almost surely, then
\[
 \overline d_X(s,u)=
 \begin{cases}
 A(s-q_0),&q_0\le s\le h,\\
 -\infty,&s\notin[q_0,h].
 \end{cases}
\]
\end{theorem}

\begin{proof}
For $q(u)>0$, Proposition~\ref{prop:Young} gives the continuous
version near $u$. When $q(u)=0$, apply the fixed-interval construction
leading to \eqref{eq:smallUniformField}. That estimate requires only
$q\ge0$ and the local Young condition. Almost surely all local atoms
lie off $u$, where $q>0$, so each finite truncation is continuous.
A uniformly convergent subsequence gives a continuous modification
through $u$. Lemma~\ref{lem:remote} supplies the continuous anchor
as a function of $H(t)$. In either case, cover the punctured
neighborhood by countably many compact intervals on which
Proposition~\ref{prop:interpolatedcomparison} applies.  Fractional
integration and Proposition~\ref{prop:noisegeometry} give
\[
 q(t)+h_B(t)\le h_{P(\cdot,q(t))}(t)\le H(t)<1.
\]
The exceptional-set emptiness assertion in
Proposition~\ref{prop:noisegeometry}, applied on shrinking rational
intervals, also implies the pointwise statement
\begin{equation}\label{eq:noncuspminimum}
 h_{J_B}(t)>h_B(t)+1\quad\Longrightarrow\quad
 h_B(t)\ge\frac{\beta(t)}2.
\end{equation}
Indeed, if the right inequality failed, a rational $\kappa>h_B(t)$
and a small interval with $2b_I\kappa<1$ would contradict that
emptiness assertion.

Under \eqref{eq:allpointthreshold}, shrink the neighborhood so that
$3\gamma>1+\sup\beta$.  Since $\beta>1/2$, we also have
$\gamma>1/2$.  At a cusp put $\eta=h_B(t)\le\beta(t)$.
The untruncated error lower bound exceeds $q(t)+\eta$, since
\[
 \gamma+\kappa_\gamma(t)\eta-\eta
 =\gamma-\alpha(t)(1-\gamma)\eta
 \ge2\gamma-1>0.
\]
At a noncusp, \eqref{eq:noncuspminimum} instead gives
\[
 q(t)+\gamma+\kappa_\gamma(t)h_B(t)
 \ge q(t)+\frac{3\gamma+\beta(t)-1}{2}>H(t).
\]
In both cases the cap at one in \eqref{eq:interpolatederror} remains
strictly above the frozen exponent, which is at most $H(t)<1$.
The error therefore cannot change that exponent.  This proves the
all-point identification, \eqref{eq:pointbounds}, and the
cusp equality.

For the interior spectrum, fix
$s$ in the open range of \eqref{eq:partialspectrum}, and
choose a small interval $I$ about
$u$ on which
\[
 0<\eta_s(t):=s-q(t)<\beta(t),\qquad
 \alpha(t)(1-\gamma)\eta_s(t)<\gamma,
 \qquad \kappa_I:=\sup_I\eta_s<1/b_I,
\]
where $b_I=\sup_I\alpha$.  The variable-level set
$\{h_B=\eta_s\}$ has dimension
$D_I=\sup_I\alpha(t)\eta_s(t)$.  Its noncusp subset has dimension
at most $\max\{0,2b_I\kappa_I-1\}$.  As $I$ shrinks to $u$, both
$D_I$ and $b_I\kappa_I$ tend to
$d_0=A(s-q_0)\in(0,1)$.  The exceptional dimension is strictly
smaller than $D_I$ for small $I$.  At every remaining point,
the frozen exponent equals $s$.  Moreover,
\[
 q(t)+\gamma+\kappa_\gamma(t)\eta_s(t)>q(t)+\eta_s(t)=s,
\]
so \eqref{eq:interpolatederror} transfers the exponent to $X$.
Removing $u$ does not change the positive dimension.  This proves
the lower bound.

Conversely, at a point of $I\setminus\{u\}$ with $h_X(t)=s$,
one must have $h_B(t)\le\eta_s(t)$.  Otherwise the frozen exponent
is at least $q(t)+h_B(t)>s$, and the error exponent is also larger
than $s$, because $\kappa_\gamma(t)>0$ and the last displayed
inequality holds.  Their sum would then have exponent larger than
$s$, a contradiction.  Thus the exact level set is contained in
$\{h_B\le s-\inf_Iq\}$.  Its dimension is at most
$b_I(s-\inf_Iq)$.  Shrinking $I$ proves
\eqref{eq:partialspectrum}.  If $\gamma\ge1/2$, then
$\gamma/[A(1-\gamma)]\ge1/A$, which proves the full-interior
assertion, including $\gamma=1/2$.

For the window spectrum, assume \eqref{eq:allpointthreshold} and
the additional pointwise condition at $u$.  The pointwise bounds
exclude windows outside $[q_0,h]$ on sufficiently small neighborhoods,
by continuity of $q$ and $H$.  Fix $q_0<s<h$ and small $\varepsilon>0$.
The exact level $s$ provides the lower bound $A(s-q_0)$.
On a small interval $I$ about $u$, the upper window
$\{h_X<s+\varepsilon\}$ is contained, apart from $u$, in
\[
 \{h_B\le s+\varepsilon-\inf_Iq\}.
\]
For small $I$ and $\varepsilon$ the threshold is below $1/b_I$,
and its dimension is at most
$b_I(s+\varepsilon-\inf_Iq)$.  First shrink $I$ and then let
$\varepsilon\downarrow0$ to obtain the desired interior value.
At $s=q_0$, the same estimate has limiting upper bound
$A\varepsilon$, while exact levels in $(q_0,q_0+\varepsilon)$
ensure nonempty windows in every neighborhood.  The limiting
dimension is therefore zero.  At $s=h$, choose exact interior
levels in $(h-\varepsilon,h)$. Their dimensions approach one,
which is also the ambient upper bound.  This proves the asserted
window spectrum.
\end{proof}

\begin{corollary}[Uniform regularity and atom singularities]\label{cor:uniform}
On an ordinary strictly supercritical interval under the assumptions of
Proposition~\ref{prop:fixedcomparison}, every Poisson jump location $T_j$ satisfies
\begin{equation}\label{eq:atomexp}
 h_X(T_j)=q(T_j)\quad\hbox{almost surely, simultaneously}.
\end{equation}
The local uniform H\"older exponent
\[
 h_X^{\mathrm{unif}}(u)=\lim_{\rho\downarrow0}
 \sup\{\eta\ge0:X\hbox{ is uniformly }\eta\hbox{-H\"older on }
                         (u-\rho,u+\rho)\}
\]
equals $q(u)$. The local Young condition alone suffices for both assertions.
\end{corollary}

\begin{proof}
At a jump, $h_B=0$ and $h_{J_B}=1$, so the frozen exponent is $q$.
Since $q<1$ and $\gamma>0$, the cutoff in
\eqref{eq:sharptruncated} is strictly larger than $q$, so that comparison
preserves the exponent.  For uniform regularity, work on a compact
observation interval $I$ and a local source interval $J$.  The Young
condition and $H<1$ imply
$q(t)<1-\beta(t)\le1-1/b_J<\gamma$.  Fractional integration of the
bounded path $B$ gives a uniform time-increment bound of every order below
$\inf_Iq$ for $P(t,q)$ at a fixed order in the compact range of $q$.
The order derivative of $P$ is uniformly bounded, and $q$ is
$\gamma$-H\"older.  Corollary~\ref{cor:rough-H-composition} gives a
$\gamma$-H\"older remainder.  Therefore $X$ is uniformly H\"older of
every order below $\inf_Iq$ on $I$. The Poisson locations are dense, and their
exponents in \eqref{eq:atomexp} give the opposite inequality as $I$
shrinks to $u$.
\end{proof}

\subsection{Exact endpoints and deterministic level sets}

For the additive multistable motion, Le Gu\'evel and L\'evy V\'ehel
\cite{LGV20} relate the upper endpoint of the global spectrum to the
minimum set of the stability index. For $X$ the relevant deterministic
set is a level set of $H$. To identify its contribution we first
restrict the pointwise exponent to a fixed compact set.

\begin{lemma}[Typical exponents on a deterministic set]
\label{lem:Frostmantypical}
On a strictly supercritical interval, suppose the hypotheses of
Proposition~\ref{prop:fixedcomparison} hold and $3\gamma>1+\sup\beta$.
For every fixed deterministic compact set $F$ in that interval,
\[
 \dimH\{t\in F:h_X(t)=H(t)\}=\dimH F
 \quad\hbox{almost surely}.
\]
We retain the convention $\dimH\varnothing=-\infty$.
\end{lemma}

\begin{proof}
At each fixed deterministic point, the Poisson approximation exponent
is one almost surely, so $h_B(t)=\beta(t)$ almost surely.
The fractional-integration sandwich and the all-point identification
in Theorem~\ref{thm:spectrum} therefore
give $h_X(t)=H(t)$ almost surely.  If $0<s<\dimH F$, take a
deterministic Frostman measure $\nu_s$ on $F$ satisfying
$\nu_s(B(t,r))\le C_sr^s$.  Joint measurability follows from path continuity. For exponents below one,
the local oscillation bounds can be tested using rational increments and orders.  Fubini's
theorem therefore gives
\[
 \nu_s\{t:h_X(t)\ne H(t)\}=0\quad\hbox{almost surely}.
\]
The restriction of $\nu_s$ to the complementary set retains its
Frostman bound and positive total mass, so that set has dimension at
least $s$.  Use a countable sequence $s\uparrow\dimH F$.
If $F$ is nonempty and has dimension zero, choose one deterministic
point in $F$ to obtain nonemptiness almost surely.  The upper bound
is inclusion in $F$.
\end{proof}

\begin{theorem}[The exact upper endpoint]
\label{thm:upperendpoint}
Assume the hypotheses of Theorem~\ref{thm:spectrum}, with
$3\gamma>1+\beta(u)$, and assume $h_X(u)=h=H(u)$ almost surely.
If every neighborhood of $u$ contains a point $t$ with $H(t)>h$,
then
\[
 d_X(h,u)=1\quad\hbox{almost surely}.
\]
Otherwise $H\le h$ on a neighborhood of $u$, and
\[
 d_X(h,u)=
 \lim_{\rho\downarrow0}
 \dimH\{t\in(u-\rho,u+\rho):H(t)=h\}
 \quad\hbox{almost surely}.
\]
\end{theorem}

\begin{proof}
In the first case choose a deterministic sequence $w_n\to u$ with
$H(w_n)>h$.  For all sufficiently large $n$,
$q(w_n)<h<H(w_n)$ and $3\gamma>1+\beta(w_n)$.  The interior spectrum
at these countably many points gives
\[
 d_X(h,w_n)=\alpha(w_n)(h-q(w_n))\longrightarrow1.
\]
Every neighborhood of $u$ contains arbitrarily late $w_n$, so its
exact level-$h$ set has dimension one.

In the second case, the pointwise upper bound
$h_X(t)\le H(t)\le h$ shows that, away from $u$,
$E_X(h)\subset\{H=h\}$.  Intersect this closed deterministic level
set with countably many compact annuli avoiding $u$.  Apply
Lemma~\ref{lem:Frostmantypical} to those compact sets, and use
countable stability of Hausdorff dimension.  Include the point $u$,
whose exponent is $h$ by assumption, and take a countable decreasing
sequence of neighborhoods.  This proves the equality.
\end{proof}

\begin{example}[Every upper endpoint dimension occurs]
\label{ex:endpointdimension}
Fix a constant index $A\in(1,2)$ and $h\in(1/A,1)$.  For any
$d\in[0,1]$, choose a deterministic compact set $F$ containing a
fixed point $u\ne0$ and having local Hausdorff dimension $d$ at $u$.
For $0<d<1$, one may use the two-branch self-similar Cantor set with
contraction ratio $2^{-1/d}$. A singleton and an interval give $d=0$
and $d=1$, respectively.
There is a nonnegative $C^\infty$ function $\psi$, bounded by one,
whose zero set locally is $F$.  For instance, on each bounded gap
$(a,b)$ one may set
\[
 \psi(t)=\exp\!\left(-\frac1{(t-a)(b-t)}\right),
 \qquad a<t<b,
\]
and set $\psi=0$ on $F$.  Its derivatives tend to zero at the gap
endpoints, uniformly for small gaps, so the resulting function is
smooth locally.  On complementary components meeting the boundary of
the observation interval, use a positive smooth function flat at the
finite endpoint in $F$.  For a singleton, one may simply use
$\psi(t)=\exp(-1/(t-u)^2)$ off $u$ and $\psi(u)=0$.
Choose $0<\varepsilon<h-1/A$ and put
$H=h-\varepsilon\psi$.  Then $H$ is smooth and strictly
supercritical. Lemma~\ref{lem:Frostmantypical} applied to $\{u\}$
gives $h_X(u)=h$ almost surely, so Theorem~\ref{thm:upperendpoint} yields
\[
 d_X(h,u)=d,
 \qquad \overline d_X(h,u)=1.
\]
Thus even with smooth parameters the exact upper endpoint records
the geometry of the deterministic maximum set of $H$.
\end{example}

\begin{example}[The exact lower endpoint may be absent]\label{ex:endpoints}
Let $\alpha\equiv A\in(1,2)$, $1/A<h<1$, and $u\ne0$.
Choose $H(t)=h+c(t-u)^2$ locally, with $c>0$ small enough that $H<1$.
Then $q(t)>q(u)$ for $t\ne u$, and the pointwise lower bound gives
$h_X(t)\ge q(t)>q(u)$ there.  Lemma~\ref{lem:Frostmantypical} gives
$h_X(u)=h$ almost surely at the fixed point $u$.  Hence the exact level $q(u)$ is absent
from a small neighborhood, while its window spectrum has value zero.
\end{example}

\section{A positive critical contact}\label{sec:contact}

At a positive contact, $q(u)=0$ while $q(t)>0$ on either side.
The exponents at nearby jump locations then approach zero. The value
at $u$ has a different exponent, determined by the critical tangent.

\begin{theorem}[Critical contact]\label{thm:contact}
Let $u\ne0$, $A=\alpha(u)\in(1,2)$, $h=1/A$, and suppose
\[
 H(t)=h+c|t-u|^h\quad\hbox{near }u,\qquad c>0.
\]
Assume $\beta\in C^\gamma$ locally for some
\begin{equation}\label{eq:contactHolder}
 \frac{1+h}{3}<\gamma\le1,
\end{equation}
and suppose that, for some $c_0>0$,
\begin{equation}\label{eq:contactpositive}
 q(u+s)=H(u+s)-\beta(u+s)\ge c_0|s|^h
\end{equation}
for all sufficiently small nonzero $s$.
Then $X$ has continuous paths on a sufficiently small neighborhood of
$u$, and
\begin{equation}\label{eq:contactlimit}
 r^{-h}\{X(u+r\cdot)-X(u)\}
 \xrightarrow[M_1]{\st} L_A+c|\cdot|^hD_u.
\end{equation}
This convergence cannot hold in $J_1$.  Almost surely,
\begin{equation}\label{eq:contactregularity}
 h_X(u)=h,\qquad h_X^{\mathrm{unif}}(u)=0,
 \qquad E_X(0)\cap(u-\rho,u+\rho)=\varnothing
\end{equation}
for sufficiently small $\rho>0$, whereas
\begin{equation}\label{eq:contactspectrum}
 d_X(s,u)=
 \begin{cases}
 As,&0<s\le h,\\
 -\infty,&\text{otherwise}.
 \end{cases}
\end{equation}
The window spectrum equals $As$ on $0\le s\le h$, including value
zero at $s=0$, and is $-\infty$ elsewhere.
\end{theorem}

\begin{proof}
Since $h>1/2$, one has $(1+h)/3>1-h$.  By continuity of $\alpha$,
the local interval can be chosen so that
$\gamma>1-1/\sup_I\alpha$.  The Hurst profile is
$g(v)=c|v|^h$, and \eqref{eq:contactpositive} is branch (i) of
Theorem~\ref{thm:M1}.  That theorem gives the continuous modification,
\eqref{eq:contactlimit}, the failure of $J_1$ convergence, and
$h_X(u)=h$.

On the punctured neighborhood, $H\in C^1$ and $q>0$.  Condition
\eqref{eq:contactHolder} implies both $\gamma>1/2$ and
$3\gamma>1+\beta(u)$.  Theorem~\ref{thm:spectrum} therefore gives
the full open interior spectrum $d_X(s,u)=As$ for $0<s<h$ and,
on a smaller punctured neighborhood,
\[
 q(t)+h_B(t)\le h_X(t)\le H(t).
\]
In particular $h_X(t)>0$ there.  Together with $h_X(u)=h>0$, this
proves the absence of zero-exponent points.  The dense Poisson atom
locations have exponents $q(T_j)$, which tend to zero along atoms
approaching $u$. It follows that the local uniform exponent is zero.

Since $H(t)>h$ at every nearby $t\ne u$, Theorem~\ref{thm:upperendpoint}
gives $d_X(h,u)=1=Ah$.  For each $s>h$, continuity of $H$ and the
upper pointwise bound exclude level $s$ from sufficiently small
neighborhoods.  Negative levels and level zero are absent.  This proves
\eqref{eq:contactspectrum}.  The closed window spectrum follows from
Theorem~\ref{thm:spectrum}, using $q(u)=0$ and $h_X(u)=h$.
\end{proof}

\begin{remark}
The positivity condition \eqref{eq:contactpositive} follows automatically
when $\gamma>h$, since then
$\beta(u+s)-\beta(u)=o(|s|^h)$.  It also follows when
$\beta(t)\le\beta(u)$ near $u$, independently of the comparison between
$\gamma$ and $h$.  The second possibility permits spatial indices
rougher than the prescribed critical Hurst cusp.
\end{remark}

\begin{example}[A singular continuous index]\label{ex:Cantor}
Let $C$ be the usual Cantor distribution function, extended constantly
outside $[0,1]$, and take $u=1/3$,
\[
 \beta(t)=\frac35+\frac1{50}\bigl(C(t)-C(1/3)\bigr),\qquad
 \alpha(t)=1/\beta(t).
\]
Its range lies in $[0.59,0.61]$, so $1<\alpha<2$.  The function
$\beta$ is singular continuous and has the uniform H\"older bound
$\gamma=\log2/\log3>3/5$.  Its variation measure also satisfies
$\mu([t-s,t+s])\le Cs^\gamma$, and hence the Dini condition
\eqref{eq:Dini}.
With $H(t)=3/5+c|t-u|^{3/5}$ locally, condition
\eqref{eq:contactpositive} follows from $\gamma>3/5$.
Theorem~\ref{thm:contact} gives pointwise exponent $3/5$, local uniform
exponent zero, and exact spectrum $(5/3)s$ for $0<s\le3/5$.
This index lies outside the absolutely continuous class.
\end{example}

\begin{example}[A rougher spatial index with unbounded variation]
\label{ex:criticalNonBV}
Fix $u\ne0$, put $\gamma=11/20$, and define
\[
 W(t)=(1-2^{-\gamma})\sum_{n=0}^\infty2^{-n\gamma}\cos(2^nt),
 \qquad
 \beta(t)=\frac35+\frac1{100}\bigl(W(t-u)-1\bigr).
\]
Then $W(0)=1$, $|W|\le1$, and splitting its series at
$2^n|t-s|\asymp1$ gives $W\in C^\gamma$.
Consequently $\beta(u)=3/5$, $0.58\le\beta\le0.60$, and
$1<\alpha=1/\beta<2$.  At $t_m=2^{-m}$ all terms in
$W(0)-W(t_m)$ are nonnegative, and the term $n=m$ gives
\[
 W(0)-W(t_m)\ge c\,t_m^\gamma.
\]
Thus the pointwise H\"older exponents of $\beta$ and $\alpha$ at $u$
are exactly $11/20$, strictly below $3/5$.

The function $W$ has unbounded variation on every nonempty open interval.
Suppose otherwise and choose a nonnegative smooth function $\varphi$
compactly supported in such an interval with $\int\varphi>0$.
Then $\varphi W$ would be a compactly supported BV function, so its
Fourier transform would satisfy
$|\xi\widehat{\varphi W}(\xi)|\le C$.
The lacunary expansion, however, gives
\[
 \widehat{\varphi W}(2^m)
 =\frac{1-2^{-\gamma}}2\,2^{-m\gamma}\widehat\varphi(0)
                 +o(2^{-m\gamma}).
\]
For this error estimate, nonresonant frequencies with $n\le m$ are
at distance at least $2^{m-1}$ from $2^m$, and those with $n>m$ are
at distance at least $2^{n-1}$.  Rapid decay of $\widehat\varphi$
makes their total $o(2^{-m\gamma})$.  Multiplication by $2^m$
contradicts the BV bound.  The same unbounded-variation conclusion holds
for $\beta$ and for $\alpha$, since the reciprocal map is Lipschitz
on their compact positive ranges in both directions.

Set $H(t)=3/5+c|t-u|^{3/5}$ locally.  Since $\beta(t)\le\beta(u)$,
one has $q(t)\ge c|t-u|^{3/5}$.  Moreover,
\[
 \frac{11}{20}>\frac{1+3/5}{3}=\frac8{15}.
\]
Theorem~\ref{thm:contact} therefore gives the full critical $M_1$
limit and spectrum for a spatial index rougher than $H$ at $u$ and
having unbounded variation on every open interval.
\end{example}

\section{Further questions}\label{sec:questions}

When $1-1/\sup\alpha<\gamma<1/2$, the comparison in
Proposition~\ref{prop:interpolatedcomparison} gives the spectrum only
below $q_0+\gamma/[A(1-\gamma)]$. Above this cutoff the error and the
fractional integral may have the same pointwise exponent. Determining
whether cancellation occurs there would also clarify the role of the
stronger condition $3\gamma>1+\beta(u)$ in the all-point result.

At the boundary $H(u)\alpha(u)=1$, the proof accommodates both
H\"older indices and continuous BV indices whose variation measures
satisfy \eqref{eq:Dini}. A criterion formulated directly in terms of
the variation of the source kernels could cover both cases.
Proposition~\ref{prop:counterexample} shows that such a criterion must
also control how $H$ varies immediately after a noise atom if it is
to imply $M_1$ convergence.

For $H(u)\alpha(u)<1$, the stable $L^p$ limit describes local
increments even when the kernel is unbounded at the diagonal.
Identifying the singularities in this region requires pointwise
regularity estimates for unbounded paths.

\appendix
\section{Poisson geometry for a continuous spatial index}\label{app:Poisson}

This appendix proves Proposition~\ref{prop:noisegeometry}. Work on compact
intervals with $1<a_I\le\alpha\le b_I<2$. All probability-one assertions
are first made for rational intervals and rational slack parameters,
then intersected. The resulting event supports the simultaneous
pointwise statements used above.

\begin{lemma}[Poisson approximation input]\label{lem:Poissoninput}
Let $\{(T_j,R_j)\}$ be a Poisson point process of intensity
$\dd t\dd R/R^2$ on $\R\times(0,1)$.  Define
\[
 \delta(t)=\sup\{d\ge1:|t-T_j|\le R_j^d
                  \text{ for infinitely many }j\}.
\]
On one event of probability one, $\delta(t)\ge1$ for every $t\in\R$, and, for every nondegenerate compact interval $I$ and every
continuous $f:I\to(1,\infty)$,
\[
 \dimH\{t\in I:\delta(t)=f(t)\}
       =\sup_{t\in I}\frac1{f(t)}.
\]
For each fixed deterministic $t$, $\delta(t)=1$ almost surely.
\end{lemma}

\begin{proof}
On the unit interval, the balls of radius $R_j$ cover every interior
point infinitely often almost surely \cite[Proposition~17]{BFJS10}.
The localized approximation theorem then gives the exact-target
dimension \cite[Theorem~1.4]{BS11}. Section~5.4 of \cite{BS11}
verifies the required conditions for this Poisson intensity. These
conditions concern the realized point system, so the same event works
for all continuous targets. To localize, use
$(t,R)\mapsto((t-a)/L,R/L)$ on an interval of length $L$.
The intensity is invariant. At exponent $d$ the transformed power test
has the constant factor $L^{d-1}$, which leaves the supremal exponent
unchanged since $R_j\to0$ along local approximating sequences.
At $d=1$ the covering test is unchanged. Intersect the events for
intervals with rational endpoints. For any compact interval, exhaust
its interior by rational subintervals and extend the target
continuously where needed. The two endpoints have dimension zero.
For each fixed $t$ and each $d>1$, the expected number of sufficiently
small balls of radius $R^d$ covering $t$ is finite, since
$\int_0^1 R^{d-2}\dd R<\infty$.  Taking rational $d>1$ and using the
covering lower bound proves $\delta(t)=1$ almost surely.
\end{proof}

\subsection{Uniform small-jump oscillations}\label{app:small}

Let $B^{\le e}$ be the compensated martingale of marks $|j|\le e$.
For an interval $Q$ of length $\ell$, its exponential martingale gives
\begin{equation}\label{eq:smallosc}
 \PP\left(\sup_{t\in Q}|B^{\le e}(t)-B^{\le e}(\inf Q)|>Kme\right)
 \le2\exp\{-Km+C\ell e^{-b_I}\}.
\end{equation}
Indeed use the exponential parameter $1/e$, symmetry, and
$\cosh(j/e)-1\le C(j/e)^2$ for $|j|\le e$, so the compensator is bounded
by $C\ell e^{-b_I}$. Apply the same estimate to the negative martingale.
Choose $K$ large enough to sum over an exponentially growing number
of dyadic cells. It follows that, whenever
\[
 e_m=2^{-m(1+\varepsilon)},\qquad
 \ell_m=2^{-m\delta},\qquad \delta>b_I(1+\varepsilon),
\]
all intervals of length at most a fixed multiple of $\ell_m$ have
small-jump oscillation at most $Cme_m$, eventually almost surely.
An arbitrary such interval lies in a bounded number of adjacent cells.
The same conclusion applies to any geometric choices of $e_m,\ell_m$
for which $\ell_m e_m^{-b_I}$ is bounded.

\subsection{Normalized Poisson radii and pointwise exponents}\label{app:radii}

For each Poisson mark $(T_j,J_j)$, discard its sign and define
\begin{equation}\label{eq:radii}
 R_j=\frac{\alpha(T_j)}{2c(\alpha(T_j))}|J_j|^{\alpha(T_j)}.
\end{equation}
A change of variables in \eqref{eq:Levy} shows that $(T_j,R_j)$ has
intensity $\dd t\dd R/R^2$. Restricting to $0<R_j<1$ gives the system of
Lemma~\ref{lem:Poissoninput}. Put
\[
 \delta(t)=\sup\{d\ge1:|t-T_j|\le R_j^d\text{ for infinitely many }j\}.
\]
Lemma~\ref{lem:Poissoninput} gives $\delta(t)\ge1$ simultaneously
at every interior point and supplies the exact continuous-target dimensions.

At nonjump points, we claim
\begin{equation}\label{eq:Bexponent}
 h_B(t)=\frac1{\alpha(t)\delta(t)},
\end{equation}
with value zero if $\delta(t)=\infty$. If $d<\delta(t)$, the
corresponding infinitely many jumps and continuity of $\alpha$ give
the upper bound $h_B(t)\le1/(\alpha(t)d)$. Indeed a pointwise
estimate $|B(s)-P(s-t)|\le C|s-t|^\sigma$ controls both one-sided
values at a nearby jump $T_j$, so $|J_j|\le2C|T_j-t|^\sigma$. Let $d\uparrow\delta(t)$ when $\delta(t)>1$.
If $\delta(t)=1$, use the infinitely many covering balls at $d=1$.

For the lower bound fix $\eta>\delta(t)$ and a local interval $I$.
Eventually no jump satisfies $|t-T_j|\le R_j^\eta$. Hence jumps
within distance $r$ of $t$ have
$|J_j|\le Cr^{1/(\eta b_I)}$, apart from finitely many locations
that disappear when $r$ is small. Apply \eqref{eq:smallosc} at
$r=2^{-n}$ and cutoff $e_n=Cr^{1/(\eta b_I)}$. Since
$re_n^{-b_I}=O(r^{1-1/\eta})$, the uniform dyadic estimate gives
\[
 \sup_{|s-t|\le r}|B(s)-B(t)|
       \le C\log(1/r)r^{1/(\eta b_I)}.
\]
Let $\eta\downarrow\delta(t)$ through rational values and shrink $I$
to $t$. This proves \eqref{eq:Bexponent} under continuity alone.
At jumps $h_B=0$ by definition. At a fixed deterministic point,
Lemma~\ref{lem:Poissoninput} and the absence of a fixed jump give
$h_B(t)=\beta(t)$ almost surely.

For a continuous target $\eta>0$ with $\alpha\eta<1$, apply
Lemma~\ref{lem:Poissoninput} with the continuous target
$f(t)=1/(\alpha(t)\eta(t))>1$. The exact-level dimension is
$1/\inf_If=\sup_I\alpha\eta$, giving \eqref{eq:variablelevel}.  The countable Poisson locations have
zero noise exponent. Removing them preserves the positive dimension of the target set.
The event in Lemma~\ref{lem:Poissoninput} works for all such targets. To prove \eqref{eq:sublevel}, take
$1<d<1/(b_I\kappa)$ for $\kappa>0$. Apart from the countable jump
locations, the sublevel set lies in the limsup of balls of radius
$R_j^d$. For any $D>1/d$, the expected sum of $R_j^{dD}$ on a bounded
source neighborhood is finite because
$\int_0^1 R^{dD-2}\dd R<\infty$. The limsup has dimension at most
$1/d$. Let $d\uparrow1/(b_I\kappa)$, or take arbitrarily large $d$
when $\kappa=0$.

\subsection{A simultaneous upper bound for the primitive}\label{app:primitive}

Shrink $I$ when needed so that $1+b_I<2a_I$. Choose
$a'<a_I$ and $b'>b_I(1+\varepsilon)$, with $b'>a'$ and
$(1+b')/a'<2$, choosing $\varepsilon$ sufficiently small first. At scale $m$
let the macrocell length be $R_m=2^{-ma'}$ and the microcell length
be $\ell_m=2^{-mb'}$. In each microcell consider the event of exactly
one mark with size in $[2^{-m},2^{1-m}]$ in absolute value, located
in its central third, and no other mark larger than
$e_m=2^{-m(1+\varepsilon)}$ in that microcell. Its probability is at least
\[
 c\ell_m2^{ma_I}\exp(-C\ell_me_m^{-b_I})
                   \ge c'\ell_m2^{ma_I}.
\]
Disjoint microcells have independent events. Therefore the probability
that a macrocell has no successful microcell is at most
$\exp\{-c2^{m(a_I-a')}\}$. A union over all macrocells and
Borel--Cantelli show that every macrocell eventually contains one.

Let $\tau$ be its isolated jump time and choose
$\rho_m\asymp\ell_m$ so that $[\tau-\rho_m,\tau+\rho_m]$ lies in the
microcell. The uniform small-jump estimate gives
\begin{equation}\label{eq:primitivejump}
 |J_B(\tau+\rho_m)-2J_B(\tau)+J_B(\tau-\rho_m)|
       \ge c2^{-m}\ell_m.
\end{equation}
This follows by writing the second difference as
$\int_0^{\rho_m}(B(\tau+s)-B(\tau-s))\dd s$. The jump term is
$\rho_mJ$, and the error is at most $C\rho_mme_m$.

For any point $t$ in the macrocell, all three evaluation points in
\eqref{eq:primitivejump} are within $CR_m$ of $t$. A pointwise
H\"older bound of order $\zeta\in(1,2)$ at $t$ has an affine
polynomial, annihilated by this second difference. It would bound
the left side by $CR_m^\zeta$. This is impossible if
$a'\zeta>1+b'$. Hence $h_{J_B}(t)\le(1+b')/a'$.
Shrink rational intervals to each $t$ and let the slack parameters
decrease to zero. This proves
$h_{J_B}(t)\le1+1/\alpha(t)$ simultaneously. The limiting upper bound is less than two, so exponents $1<\zeta<2$ suffice. At a jump, directly $h_{J_B}=1$.

\subsection{Pairs of jumps and the noncusp exception}\label{app:pairs}

Fix $\delta>b_I(1+\varepsilon)$, $e_m=2^{-m(1+\varepsilon)}$, and
$\ell_m=2^{-m\delta}$. Cover by grid intervals $Q$ of length comparable
to $\ell_m$, and let $3Q$ have the same center and three times the length.
Define $F_{\delta,\varepsilon}$ as the limsup of the unions of $3Q$
for which the number of marks in $3Q$ with $|j|>e_m$ is at least two.
Counting in the enlarged cell captures pairs across grid boundaries.
A cell has mean mark count at most
$C\ell_me_m^{-b_I}$, so the expected number of such cells is at most
$C\ell_me_m^{-2b_I}$. Their expected $d$-dimensional covering sum is
bounded by
\[
 C\sum_m2^{-m\{\delta(1+d)-2b_I(1+\varepsilon)\}}.
\]
It follows that
\begin{equation}\label{eq:pairdim}
 \dimH F_{\delta,\varepsilon}
 \le\max\left(0,\frac{2b_I(1+\varepsilon)}\delta-1\right),
\end{equation}
and the set is empty if the expression before the maximum is negative.

We show that outside this paired-jump set, points with
$h_B(t)<1/\delta$ are cusps. We first use a physical-jump observation.
For $\xi>b_I$, if $t$ eventually avoids all balls
$|t-T_j|\le|J_j|^\xi$, the largest jump within radius $r$ is at most
$r^{1/\xi}$. Equation \eqref{eq:smallosc} at that cutoff proves
$h_B(t)\ge1/\xi$. Consequently, if $h_B(t)=h_*<1/b_I$, then for
every $b_I<\xi<1/h_*$ infinitely many jumps satisfy that inequality.

Take $t\notin F_{\delta,\varepsilon}$ with $h_*<1/\delta$.
Choose $\delta<\delta'<\xi<1/h_*$. Along the approximating jumps of
size $|J_j|\asymp2^{-m}$, the distance from $t$ is much smaller than
$\rho_m=2^{-m\delta'}$. These jumps are the only marks above $e_m$
in the larger window of radius comparable to $2^{-m\delta}$.
The small-jump estimate on the $\rho_m$ scale applies since
$\delta'>b_I(1+\varepsilon)$. The argument of
\eqref{eq:primitivejump} now gives a second difference of magnitude
at least $c2^{-m}\rho_m$, with its three arguments within $C\rho_m$
of $t$. Thus $h_{J_B}(t)\le1+1/\delta'$. Let $\delta'\uparrow1/h_*$.
Ordinary integration gives the reverse inequality
$h_{J_B}(t)\ge h_*+1$, so equality holds. If $h_*=0$, take
arbitrarily large $\delta'$. At jumps the primitive has exponent one.

For $\kappa<1/b_I$, choose $\varepsilon>0$ small and
$b_I(1+\varepsilon)<\delta<1/\kappa$. The preceding argument puts
$\mathcal O_\kappa(I)$ inside $F_{\delta,\varepsilon}$.
Let $\delta\uparrow1/\kappa$ and $\varepsilon\downarrow0$ in
\eqref{eq:pairdim}. This proves the exceptional-set bound and its
emptiness assertion. For $\kappa=0$ use arbitrarily large $\delta$.
Together with the preceding subsections this completes the proof of
Proposition~\ref{prop:noisegeometry}.

\end{document}